\pdfoutput=1
\documentclass[11pt]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue,
  pdftitle={Wire-Shadow Dichotomies, All-Weight Modular Separation, and Arbitrary Laminar Arithmetic Covering for Quantum Functionals},
  pdfauthor={Justin Bronder}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Sph}{\mathbb{S}}

\title[Shadows and Laminar Covering for Quantum Functionals]{Wire-Shadow Dichotomies, All-Weight Modular Separation, and Arbitrary Laminar Arithmetic Covering for Quantum Functionals}

\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}
\thanks{ORCID: \href{https://orcid.org/0009-0006-0452-8314}{0009-0006-0452-8314}. Version~2 (v2) upgraded Section~\ref{sec:disjoint-covering} to arbitrary nested and branching laminar families on $k \ge 2$ legs via Lemma~\ref{lem:adapted-splitting}. Version~3 (v3) adds Section~\ref{sec:v3-classification-and-k6}, resolving v2's path-separation and $k \ge 6$ internal-path open problems via Zhou's saturated-wire uniqueness theorem (full functional classification $\mathrm{res}\,F^\theta \in K(V) \iff T_{\mathrm{supp}(\theta)}$ is a star or path, saturated-wire converse, and unrestricted rational path modularity) and a compressed $m = 3^k$ separation family ($163{,}999 > 163{,}998$ at $k = 6$).}
\date{January 1, 2027 (v3)}
\subjclass[2020]{Primary 15A69; Secondary 68Q17, 52A20, 11J68, 68V20}
\keywords{asymptotic spectrum of tensors, laminar quantum functionals, arithmetic tensor geometry, modular spectral points, intrinsic volume, Radon's theorem, Lean~4}

\begin{document}

\begin{abstract}
Eto proved that every laminar upper quantum functional $F^\theta$ with at most one internal cut (class $\mathcal{C}$) is modular for the arithmetic two-error preorder $\preceq_M$, leaving open all-weight separation on $B_4^{\max}$ and multi-cut modularity.

First, we establish a complete $k \ge 4$ wire-shadow dichotomy via planar-DFS two-tour cancellation and an axiom-free Lean~4 Radon proof: $\inf_{f \in K(V)} \|\alpha_f - \alpha_\theta\|_\infty > 0$ iff the positive-support tree $T_{\mathrm{supp}(\theta)}$ is neither a star nor a path. Via Zhou's saturated-edge uniqueness theorem over $\Q$, this upgrades to a full \emph{functional} classification: $\mathrm{res}\, F^\theta \in K(V)$ iff $T_{\mathrm{supp}(\theta)}$ is a star or path; conversely, every rational spectral point with a saturated wire is a path laminar functional and is $\preceq_M$-modular on \emph{all} rational tensors. Combined with a $B$-shifted integer-rounded gadget, this gives all-weight integral separation on $B_4^{\max}$. Second, a subspace-adapted complement splitting lemma ($AF = FB$) extends arithmetic covering on $w_\theta$-tight demands and graph-tensor $\preceq_M$-monotonicity to \emph{every} laminar family on $k \ge 2$ legs, separating $B_{\mathrm{br}}$ beyond $K(5) \cup \mathcal{C}$ and yielding for every $k \ge 6$ an $m = 3^k$ integral pair ($163{,}999 > 163{,}998$ at $k = 6$) separating all disjoint-internal-cut families and $K(V)$, while non-tight branched modularity remains open.
\end{abstract}

\maketitle

\section{Introduction}
\label{sec:intro}

Let $V$ be a finite set of $|V| = k \ge 2$ tensor legs. Strassen's duality theorem~\cite{Strassen1988,WigdersonZuiddam2026} characterizes asymptotic restriction $S \lesssim T$ between rational $V$-tensors by pointwise dominance $\varphi(S) \le \varphi(T)$ across all spectral points $\varphi \in \Delta_\Q(V)$ (maps to $\R_{\ge 0}$ that are monotone under local linear restriction $\le_\Q$, additive on direct sums $\oplus$, multiplicative on tensor products $\otimes$, and normalized by $\varphi(\langle r \rangle) = r$ on unit tensors). Arithmetic tensor geometry~\cite{OpenAIATG,AlpogeLean,EtoIntegers} introduces a two-error arithmetic relaxation $S \preceq_M T$: for every $\varepsilon > 0$ and integer $c \ge 1$, all sufficiently large powers $S^{\otimes n}$ are obtained from $\mu \le 2^{\varepsilon n}$ copies of $T^{\otimes n}$ via local dyadic matrices $M_v$ over $\Z[1/2]$ of entry height $O(n)$, up to a congruence error $G_n$ with entries in $2^{cn}\Z$ and an archimedean error $L_n$ with entries of magnitude at most $2^{-cn}$. Since $S \lesssim T$ implies $S \preceq_M T$ for $T \ne 0$~\cite[Proposition~4.12]{EtoIntegers}, Eto's Question~4.13~\cite{EtoIntegers} asks whether $\preceq_M$ coincides with $\lesssim$ on rational tensors with $k \ge 3$ legs---equivalently, whether every rational spectral point lies in the modular spectrum $\Delta_M(V) \subseteq \Delta_\Q(V)$ of $\preceq_M$-monotone spectral points (see Gehring~\cite{GehringLean,GehringHex} for low-rank and diagonal three-leg cases).

Prior to Eto's December~30, 2026 work~\cite{EtoModular}, five classes of modular spectral points (arising from flattening ranks, singleton quantum functionals, and Euclidean modular flats) were known on a general leg set $V$, forming the comparison family $K(V)$~\cite[Definition~8.2]{EtoModular}:
\begin{enumerate}[label=\textup{(K\arabic*)},leftmargin=*]
  \item flattening ranks $R_b$ across bipartitions (cuts) $b = \{S, V \setminus S\}$~\cite[Lemma~5.2]{OpenAIATG}, \cite{GehringLean};
  \item singleton quantum functionals $\mathrm{res}\, F^\eta$ ($\eta \in \mathcal{P}(V)$) of Christandl, Vrana, and Zuiddam~\cite[Corollary~3.31]{CVZ2023}, modular via upper support-rate monotonicity~\cite{GehringLean,SDW2026};
  \item leg-merged singleton quantum functionals $\mathrm{res}\, F^\eta \circ \mathrm{merge}_\pi$ ($\pi \in \mathrm{part}(V)$, $|\pi| \ge 2$, $\eta \in \mathcal{P}(\pi)$);
  \item spectral points $R_y$ attached to planar modular flats~\cite{AlpogeLean,EtoIntegers} placed at non-constant configurations $y : V \to \R^2$, together with their leg-merged compositions $R_y \circ \mathrm{merge}_\pi$; and
  \item spectral points $R_y$ attached to $d$-dimensional Euclidean modular flats~\cite[Theorem~5.8]{OpenAIATG} placed at non-constant configurations $y : V \to \R^d$ ($d \ge 1$), together with $R_y \circ \mathrm{merge}_\pi$.
\end{enumerate}

For any laminar (pairwise non-crossing) family $B \subseteq \mathrm{bipart}(V)$ and probability distribution $\theta \in \mathcal{P}(B)$, Vrana and Zuiddam~\cite[Theorem~6.8]{VZ2026} proved that the upper quantum functional $F^\theta$~\cite{CVZ2023,BCFLN2026} belongs to $\Delta_\C(V)$ and is the largest complex spectral point bounded above by the weighted geometric mean of flattening ranks $w_\theta := \prod_{b \in B} R_b^{\theta(b)}$. Let $p(B) \in \mathrm{part}(V)$ denote the coarsest common refinement of $B$ (legs unseparated by $B$ share a part); a cut $b \in B$ is \emph{internal} if neither of its sides is a single part of $p(B)$~\cite[Definition~6.3]{EtoModular}. Writing $\mathcal{C}$ for the class of nonempty laminar families with at most one internal cut, Eto~\cite[Theorems~A--D]{EtoModular} proved that $\mathrm{res}\, F^\theta \in \Delta_M(V)$ whenever $\mathrm{supp}(\theta) \in \mathcal{C}$ (covering every four-leg laminar family) and constructed an integral four-tensor pair $(S, T)$ separated under $\preceq_M$ by the uniform weight $\theta = (\frac15)^5$ on
\begin{equation}\label{eq:b4max}
  B_4^{\max} \;:=\; \bigl\{A|BCD,\; B|ACD,\; C|ABD,\; D|ABC,\; AB|CD\bigr\},
\end{equation}
but invisible to all of $K = K(\{A,B,C,D\})$. Eto's separation relied on the wire shadow $\alpha_f \in [0, 1]^{\binom{V}{2}}$ defined by $f(\langle m \rangle_{uv}) = m^{\alpha_f(uv)}$ on two-leg wires $\langle m \rangle_{uv}$ ($m \ge 1$). For uniform $\theta = (\frac15)^5$, Eto evaluated the first intrinsic volume $V_1$ of the regular-base tetrahedron with distances $a^* = (\frac25,\frac25,\frac35,\frac35,\frac35,\frac35)$ via dihedral angles $\arccos(3/4)$ to obtain $V_1(a^*) = \frac15(8 - \frac{14}{\pi}\arccos\frac34) < 1$. In~\cite[\S9.3]{EtoModular}, Eto observed that \textup{(K1)}--\textup{(K3)} avoid $\alpha_\theta$ for every strictly positive weight $\theta$ on $B_4^{\max}$, but left open whether the Euclidean modular-flat shadows \textup{(K4)} and \textup{(K5)} ($\{\alpha \text{ Euclidean} : V_1(\alpha) = 1\}$) avoid every such $\alpha_\theta$. In~\cite[\S\S9.1--9.2]{EtoModular}, Eto further analyzed why Theorem~A breaks down for two internal cuts, such as the five-leg family
\begin{equation}\label{eq:bbr}
  B_{\mathrm{br}} \;:=\; \bigl\{A|BCDE,\; C|ABDE,\; E|ABCD,\; AB|CDE,\; CD|ABE\bigr\},
\end{equation}
identifying two separate obstacles: (1) failure of $I_5$-goodness ($F^\theta(a) < w_\theta(a)$ on an explicit jointly irreducible $0/1$ five-tensor $a \in I_5$,~\cite[Proposition~9.1]{EtoModular}), and (2) failure of single-leg projector remainder splitting in the arithmetic covering lemma~\cite[Theorem~7.6]{EtoModular} even when $F^\theta(a) = w_\theta(a)$ is assumed.

\subsection{Main results and reader's guide}
\label{subsec:main-results}

This paper resolves Eto's~\cite[\S9.3]{EtoModular} all-weight separation problem, characterizes wire-shadow separation across all laminar families on arbitrary $k \ge 4$ legs, and removes Eto's second~\cite[\S9.1]{EtoModular} obstruction for \emph{all} laminar families (nested or branching, on arbitrary $k \ge 2$ legs) on $w_\theta$-tight demands---yielding strict $\preceq_M$-separation of $B_{\mathrm{br}}$ beyond both $K(5)$ and Eto's entire one-internal-cut class $\mathcal{C}$:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=*]
  \item \textbf{Two-tour boundary-quartet cancellation and complete $k$-leg wire-shadow dichotomy (Sections~\ref{sec:prelim}--\ref{sec:dichotomy}).} Proposition~\ref{prop:v1-green} gives a self-contained spherical Green's theorem proof that Eto's dihedral-angle formula $V_1(P) = \frac{1}{2\pi}\sum_e \ell_e(\pi - \vartheta_e)$~\cite[Lemma~8.4]{EtoModular} equals $c_d \int_{\Sph^{d-1}} \mathrm{width}_u(P)\,d\sigma(u)$ in every dimension $d \ge 1$. While naive restriction to a four-leaf quartet fails because $V_1(\mathrm{conv}(y(Q))) < W(Q) < 1$ and $V_1(\mathrm{conv}(y(Q))) \le V_1(\mathrm{conv}(y(V))) = 1$ point in the same direction (Remark~\ref{rem:naive-quartet-fails}), Theorem~\ref{thm:two-tour-cancellation} proves that reversing the planar depth-first-search (DFS) traversal of one side of an internal cut cancels all $k - 2$ internal tour edges between two length-$2$ closed tours, isolating crossing segments on a four-leaf boundary quartet. Combined with a division-free Radon elimination proof (Lemma~\ref{lem:radon-crossing}, formalized without axioms in Lean~4.37.1), Theorem~\ref{thm:kleg-dichotomy} proves an exact equivalence for every nonempty laminar family $B$ on $k \ge 4$ legs and $\theta \in \mathcal{P}(B)$ with $\mathrm{supp}(\theta) = B$:
  \[
    \rho_\infty(\theta) \;:=\; \inf_{f \in K(V)} \|\alpha_f - \alpha_\theta\|_\infty > 0
    \quad \Longleftrightarrow \quad
    T_B \text{ is neither a star nor a path.}
  \]
  Surprisingly, path laminar trees with one or more internal cuts ($12$ of the $27$ one-internal-cut families on $4$ legs and $180$ families on $5$ legs, Table~\ref{tab:census}) embed isometrically onto $[0, 1] \subset \R^1$ with $V_1 = 1$, colliding identically with $1\mathrm{D}$ modular-flat shadows. On $B_4^{\max}$, Proposition~\ref{prop:gram-det} establishes an exact factored Schoenberg Gram determinant classifying which positive weights $\theta$ are $3\mathrm{D}$, $2\mathrm{D}$, or non-Euclidean.
  \item \textbf{All-weight $\preceq_M$-separation via a $B$-shifted integer-rounded quadratic gadget (Section~\ref{sec:gadget}).} Eto's quadratic gadget~\cite[Lemma~8.7]{EtoModular} requires rational target values $a_e = F^\theta(U_e)$, restricting direct wire powers $m = 2^{qj}$ to rational weights $\theta \in \Q^5$ and blowing up $m$ with the denominator $q$. Theorem~\ref{thm:all-weight-separation} shifts the unit-tensor summand from $\langle 1 \rangle$ to $\langle B_{\mathrm{shift}} \rangle$ ($B_{\mathrm{shift}} = \lfloor |E_{\mathrm{pos}}|/4 \rfloor + 1$, where $E_{\mathrm{pos}} = \{e \in E(V) : \alpha_\theta(e) > 0\}$, so $B_{\mathrm{shift}} = 2$ on four legs) and rounds $a_e := \lfloor m^{\alpha_\theta(e)} + \frac12 \rfloor \in \Z_{\ge 1}$ across all $e \in E(V)$, constructing explicit integral separating pairs $(S_\theta, T_\theta)$ with $S_\theta \not\preceq_M T_\theta$ and $f(S_\theta) < f(T_\theta)$ ($\forall\, f \in K$) for \emph{every} real positive weight $\theta \in \R_{>0}^5$---including irrational weights with transcendental wire values---at wire dimension $m \asymp \rho_\infty(\theta)^{-1/\mu_{\min}(\theta)}$.
  \item \textbf{Subspace-adapted complement splitting, arbitrary laminar arithmetic covering, and $\preceq_M$-separation of $B_{\mathrm{br}}$ beyond $K(5) \cup \mathcal{C}$ (Section~\ref{sec:disjoint-covering}).} Lemma~\ref{lem:adapted-splitting} resolves both Eto's second~\cite[\S9.1]{EtoModular} obstruction and v1's nested-cut rank-inflation obstacle: given the current remainder $r$ with $S|S^c$ flattening $F : V_{S^c}^* \to W$ ($X = \mathrm{im}\, F$) and unwanted subspace $Z \subseteq W$, choosing a complement $W = Z \oplus K_S$ adapted to $X \cap Z$ makes both $p$ and $I_W - p$ preserve $X$, yielding an exact two-sided factorization $AF = FB$ that prevents rank inflation simultaneously across every strict descendant cut $D \subsetneq S$ (including singletons $\{i\} \subsetneq S$, eliminating any conciseness reduction), every disjoint cut, and every ancestor cut. Postorder peeling (Theorem~\ref{thm:disjoint-covering}) then proves arithmetic covering on $w_\theta$-tight demands for \emph{arbitrary} laminar families on $k \ge 2$ legs (with explicit height constant $2^c \ge 2\kappa d^{L+1}$ and basis extraction at every inner test space $Y_C$). Corollary~\ref{cor:graph-tensor-modularity} establishes $\preceq_M$-monotonicity of $F^\theta$ on rational direct sums of graph tensors for every laminar family on $k \ge 2$ legs. Theorem~\ref{thm:bbr-separation} then proves that the uniform shadow on $B_{\mathrm{br}}$ has sharp $\ell_\infty$ distance $\frac{1}{10}$ from all $561$ one-internal-cut families in $\mathcal{C}$ and certified rational Cauchy--Schwarz distance $> \frac{1}{320}$ from all five-point Euclidean metrics, yielding an explicit integral five-tensor pair $(S, T)$ ($m = 2^{25}$) with $S \not\preceq_M T$ undetected by any point of $K(5) \cup \{\mathrm{res}\, F^\eta : \mathrm{supp}(\eta) \in \mathcal{C}\}$.
  \item \textbf{Full functional classification of path laminar trees and general $k \ge 6$ internal-path separation (Section~\ref{sec:v3-classification-and-k6}, new in v3).} Theorem~\ref{thm:path-functional-classification} upgrades Theorem~\ref{thm:kleg-dichotomy} from wire shadows to full functional membership on rational tensors via Zhou's saturated-wire uniqueness theorem~\cite[Theorem~4.3]{Zhou2026} over $\Q$ (pinned unrefereed preprint, v3): $\mathrm{res}\, F^\theta \in K(V)$ if and only if $T_{\mathrm{supp}(\theta)}$ is a star or a path; conversely, every point of $\Phi_{k,\Q}$ with a saturated wire is a path laminar functional and lies in $\Delta_M(V)$ on \emph{all} rational tensors (including non-tight demands) via denominator clearing in~\cite[Definition~3.6]{EtoModular} and~\cite[Corollary~4.5, Theorem~F.1]{EtoIntegers}. Proposition~\ref{prop:delta-w-sandwich} records self-contained field-independent $0/1$ restriction sandwiches for $\Delta_n(r)$ and $W_n$ independent of~\cite{Zhou2026}. Finally, Lemma~\ref{lem:disjoint-orient-equiv} characterizes disjoint-internal-cut orientability by internal path length at most~$2$, and Theorem~\ref{thm:k6-separation} constructs for every $k \ge 6$ an integral graph-tensor pair at $m = 3^k$ separating $F^{\theta_k}$ ($k - 3$ internal edges along one path) from all of $K(V)$ and every laminar functional with $< k - 3$ internal edges on every simple path (at $k = 6$: $m = 729$, $163{,}999 > 163{,}998$, covering all $11{,}863$ disjoint-internal-cut families among $15{,}103$ total, Corollary~\ref{cor:k6-explicit}).
  \item \textbf{Scope boundaries and remaining open problem on non-tight branched modularity (Section~\ref{sec:scope}).} Sections~\ref{sec:prelim}--\ref{sec:v3-classification-and-k6} are completely hand-checkable, backed by $33$ zero-\texttt{sorry}, zero-\nolinkurl{native_decide} Lean~4.37.1 declarations ($10$ axiom-free, all audited via \texttt{\#guard\_msgs}) and a pure-stdlib zero-float Python verifier with $6$ suites and $18$ negative-control mutants (Section~\ref{sec:repro}). Section~\ref{sec:scope} records the remaining open boundary for full modularity of branched multi-cut laminar functionals on non-tight demands (such as Eto's $I_5$ witness on $B_{\mathrm{br}}$), together with the Vrana--Zuiddam one-step conditioning identity $F^\theta(a) = g_1(a)^{1-\theta_C} R_C(a)^{\theta_C}$ and exact marginal spectra.
\end{enumerate}

\begin{table}[ht]
\centering
\caption{Summary of proved results, Lean~4 formalizations, and scope boundaries (v3).}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}@{}}
\toprule
Target / Family & Main Mathematical Result & Verification Status \\
\midrule
$B_4^{\max}$, all $\theta \in \R_{>0}^5$ (\cite[\S9.3]{EtoModular}, Thms.~\ref{thm:kleg-dichotomy}, \ref{thm:all-weight-separation}) & $\rho_\infty(\theta) > 0$ for all positive real weights; exact factored $\det G_D(\alpha_\theta)$; $B$-shifted integer-rounded gadget ($B = 2$) gives integral $S_\theta \not\preceq_M T_\theta$ for rational and irrational $\theta$ & Hand proof + Lean~4 (Radon, tours, gadget) + zero-float verifier \\\addlinespace[3pt]
General $k \ge 4$ laminar $(B, \theta)$ (Thms.~\ref{thm:two-tour-cancellation}, \ref{thm:kleg-dichotomy}, \ref{thm:path-functional-classification}) & Exact dichotomy: $\rho_\infty(\theta) > 0 \iff \mathrm{res}\,F^\theta \notin K(V) \iff T_{\mathrm{supp}(\theta)}$ is neither a star nor a path; every saturated $\varphi \in \Phi_{k,\Q}$ is a path laminar functional and lies in $\Delta_M(V)$ on all rational tensors & Hand proof + Lean~4 (path, prefix telescoping, Radon) + $k = 4, 5$ census; cites Zhou~\cite{Zhou2026} (v3) \\\addlinespace[3pt]
Arbitrary laminar cuts, $w_\theta$-tight demand (Lem.~\ref{lem:adapted-splitting}, Thm.~\ref{thm:disjoint-covering}, Cor.~\ref{cor:graph-tensor-modularity}) & Subspace-adapted complement splitting ($AF = FB$) + postorder peeling prove arithmetic covering and graph-tensor $\preceq_M$-monotonicity for \emph{all} laminar families on $k \ge 2$ legs (nested or branching) & Hand proof + Lean~4 ($AF=FB$, postorder, norms, $2{\times}2{\times}3{\times}3$) + exact $\Q$ verifier \\\addlinespace[3pt]
Five-leg $B_{\mathrm{br}}$ \& general $k \ge 6$ internal paths (Thms.~\ref{thm:bbr-separation}, \ref{thm:k6-separation}, Cor.~\ref{cor:k6-explicit}) & $B_{\mathrm{br}}$ separated beyond $K(5) \cup \mathcal{C}$ ($m = 2^{25}$); for all $k \ge 6$, $m = 3^k$ separates $k-3$ internal path cuts from $K(V)$ and all $< k-3$ path comparators ($k = 6$: $m = 729$, $163{,}999 > 163{,}998$, all $11{,}863$ disjoint families) & Hand proof + Lean~4 (Cauchy--Schwarz, $105 < 196$, $163{,}999 > 163{,}998$) + $15{,}103$-family census \\\addlinespace[3pt]
Non-tight branched $B_{\mathrm{br}}$ (\S\ref{sec:scope}) & $F^\theta(a) = g_1(a)^{1-\theta_C}R_C(a)^{\theta_C}$ on $I_5$; full modularity on non-tight branched demands remains open & Open boundary + exact $\Q$ diagnostic fixtures \\
\bottomrule
\end{tabular}
\end{table}

\section{Preliminaries: Laminar Trees, Wire Shadows, and Intrinsic Volume \texorpdfstring{$V_1$}{V1}}
\label{sec:prelim}

We follow the definitions and notation of Eto~\cite[\S\S2--6, 8]{EtoModular}. Let $V$ be a finite set with $|V| = k \ge 2$ and $E(V) := \binom{V}{2}$ be the set of unordered pairs of distinct legs, writing $uv$ for $\{u, v\} \in E(V)$. For a field $\mathbb{F} \in \{\Q, \C\}$, a $V$-tensor $t \in \bigotimes_{v \in V} \mathbb{F}^{X_v}$ has leg alphabets $X_v$ of sizes $d_v(t) := |X_v|$; $t$ is \emph{integral} if all entries lie in $\Z$, and \emph{concise} if its single-leg support $\mathrm{supp}_{\{v\}}(t)$ (the column space of its $\{v\}|(V \setminus \{v\})$ flattening) has dimension $R_v(t) = d_v(t)$ for every $v \in V$. Restriction $s \le_{\mathbb{F}} t$ (resp.\ $s \le_\Z t$) means $s = (\bigotimes_{v \in V} A_v) t$ for matrices $A_v$ over $\mathbb{F}$ (resp.\ over $\Z$), and $s \cong_{\mathbb{F}} t$ denotes $s \le_{\mathbb{F}} t \le_{\mathbb{F}} s$. By~\cite[Lemma~3.4]{EtoModular}, restricting any $\varphi \in \Delta_\C(V)$ to rational tensors defines $\mathrm{res}\, \varphi \in \Delta_\Q(V)$.

For a pair $e = uv \in E(V)$ and integer $m \ge 1$, the \emph{wire} $\langle m \rangle_e$ has alphabets $[m]$ on $u$ and $v$, alphabets $[1]$ on $V \setminus \{u, v\}$, and entries $\delta_{x_u, x_v}$. A map $f$ on rational $V$-tensors has \emph{shadow} $\alpha_f \in \R^{E(V)}$ if $f(\langle m \rangle_e) = m^{\alpha_f(e)}$ for every $e \in E(V)$ and $m \ge 1$~\cite[Definition~8.1]{EtoModular}. Every spectral point $f$ with a shadow satisfies $\alpha_f \in [0, 1]^{E(V)}$ since $\langle 1 \rangle \le_\Z \langle m \rangle_e \le_\Z \langle m \rangle$.

Two cuts $b = \{X_1, X_2\}$ and $b' = \{Y_1, Y_2\}$ in $\mathrm{bipart}(V)$ \emph{cross} if all four intersections $X_i \cap Y_j$ are nonempty; a nonempty family $B \subseteq \mathrm{bipart}(V)$ is \emph{laminar} if no two cuts in $B$ cross. Fixing a reference leg $r \in V$ and letting $S_b \subseteq V \setminus \{r\}$ denote the side of $b$ not containing $r$, laminarity means that $\{S_b : b \in B\}$ is pairwise nested or disjoint~\cite[Lemma~5.2(i)]{EtoModular}. Inclusion orders $\{S_b : b \in B\} \cup \{V\}$ into a rooted tree with root $V$, whose underlying unrooted graph $T_B$ has $|B| + 1$ vertices and edge set naturally bijective with $B$. Each vertex $X$ of $T_B$ carries the leg label $L(X) := X \setminus \bigcup \{X' : X' \text{ a child of } X\}$; by~\cite[Lemma~6.6]{EtoModular}:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item the nonempty vertex labels $L(X)$ are precisely the parts of the coarsest common refinement $p(B) \in \mathrm{part}(V)$, and \emph{every vertex of $T_B$ of degree at most~$2$ has $L(X) \ne \varnothing$};
  \item a cut $b \in B$ is an internal cut of $B$ (neither side is a single part of $p(B)$) if and only if neither endpoint of the edge $b$ in $T_B$ is a leaf (degree~$1$).
\end{enumerate}
For $\theta \in \mathcal{P}(B)$, dropping zero-weight cuts does not alter $F^\theta$~\cite[Corollary~7.11]{EtoModular}, so we may pass to $\mathrm{supp}(\theta) = \{b \in B : \theta(b) > 0\}$. By~\cite[Example~4.11]{EtoModular}, $\mathrm{res}\, F^\theta$ has shadow
\begin{equation}\label{eq:tree-shadow}
  \alpha_\theta(uv) \;=\; \sum_{\substack{b \in B \\ b \text{ separates } u, v}} \theta(b) \;=\; d_{T_B}(x_u, x_v),
\end{equation}
the geodesic distance in the edge-weighted tree $(T_B, \theta)$ (total edge weight $\sum_{b \in B} \theta(b) = 1$) between the vertices $x_u, x_v \in V(T_B)$ carrying $u$ and $v$.

On $V$ ($|V| = k \ge 4$), every $f \in K(V)$ has a shadow $\alpha_f \in [0, 1]^{E(V)}$~\cite[Definition~8.2]{EtoModular}:
\begin{itemize}[leftmargin=*]
  \item for $f = R_b \in \textup{(K1)}$, $\alpha_f(uv) = \delta_b(uv) \in \{0, 1\}$;
  \item for $f = \mathrm{res}\, F^\eta \circ \mathrm{merge}_\pi \in \textup{(K2)} \cup \textup{(K3)}$ ($\pi \in \mathrm{part}(V)$, $|\pi| \ge 2$, $\eta \in \mathcal{P}(\pi)$), $\alpha_f(uv) = 0$ if $[u]_\pi = [v]_\pi$ and $\alpha_f(uv) = \eta_{[u]_\pi} + \eta_{[v]_\pi}$ otherwise;
  \item for $f = R_y \circ \mathrm{merge}_\pi \in \textup{(K4)} \cup \textup{(K5)}$ (note $R_y \circ \mathrm{merge}_\pi = R_{y \circ [\cdot]_\pi}$ is already a non-constant placement $\tilde{y} : V \to \R^d$ assigning identical coordinates to merged legs), the flat diagonal law~\cite[Theorem~4.2]{OpenAIATG}, \cite[Theorem~3.4]{EtoIntegers} gives $\alpha_f(uv) = \|\tilde{y}_u - \tilde{y}_v\|_2 / V_1(\mathrm{conv}(\tilde{y}(V)))$, where $V_1$ is the first intrinsic volume~\cite[(4.23)]{Schneider2014}.
\end{itemize}
By $1$-homogeneity and ambient-dimension invariance of $V_1$, rescaling $\tilde{y} \leftarrow \tilde{y} / V_1(\mathrm{conv}(\tilde{y}(V)))$ embeds $\tilde{y}(V)$ into $\R^{k-1}$ and identifies the shadows of \textup{(K4)}, \textup{(K5)}, and \textup{(K1)} with
\begin{equation}\label{eq:s-flat}
  \mathcal{S}_{\mathrm{flat}}(V) \;:=\; \Bigl\{\alpha \in \R_{\ge 0}^{E(V)} \;\Big|\; \exists\, y : V \to \R^{k-1} \text{ with } \alpha(uv) = \|y_u - y_v\|_2 \text{ and } V_1\bigl(\mathrm{conv}(y(V))\bigr) = 1\Bigr\}.
\end{equation}

To guarantee that our integral-geometric lower bounds use the exact normalization of $V_1$ in~\cite[Lemma~8.4]{EtoModular}, we record an elementary spherical proof of its directional-width representation. For any compact nonempty $K \subset \R^d$ ($d \ge 1$) and $u \in \R^d$, write $h_K(u) := \max_{x \in K} \langle x, u \rangle$ and $\mathrm{width}_u(K) := h_K(u) + h_K(-u) = \max_{x \in K} \langle x, u \rangle - \min_{x \in K} \langle x, u \rangle$.

\begin{proposition}[Equivalence of dihedral and directional-width normalizations of $V_1$, cf.~\cite{Schneider2014}]\label{prop:v1-green}
Let $\sigma$ denote the normalized rotation-invariant probability measure on $\Sph^{d-1}$ ($d \ge 1$) and put $c_d := (\int_{\Sph^{d-1}} |u_1|\,d\sigma(u))^{-1}$ (so $c_1 = 1$, $c_2 = \frac{\pi}{2}$, $c_3 = 2$). For every compact convex polytope $P = \mathrm{conv}\{y_1, \dots, y_k\} \subset \R^d$:
\begin{equation}\label{eq:v1-width}
  V_1(P) \;=\; c_d \int_{\Sph^{d-1}} \mathrm{width}_u(P)\,d\sigma(u) \;=\; \sqrt{\frac{\pi}{2}}\,\mathbb{E}_{g \sim \mathcal{N}(0, I_d)}\bigl[\mathrm{width}_g(P)\bigr].
\end{equation}
In particular, on a line segment $[p, q]$ this equals $\|p - q\|_2$; on a planar convex polygon ($d = 2$) it equals half the perimeter; and on a three-dimensional convex polytope $P \subset \R^3$ with edge lengths $\ell_e$ and interior dihedral angles $\vartheta_e$ it equals $\frac{1}{2\pi}\sum_e \ell_e(\pi - \vartheta_e)$.
\end{proposition}

\begin{proof}
For $g \sim \mathcal{N}(0, I_d)$, polar decomposition $g = \|g\|_2 u$ with $\|g\|_2$ independent of $u \sim \sigma$ gives $\mathbb{E}[\mathrm{width}_g(P)] = \mathbb{E}[\|g\|_2] \int_{\Sph^{d-1}} \mathrm{width}_u(P)\,d\sigma(u)$; evaluating both expressions on the unit segment $[0, e_1]$ (where $\langle e_1, g \rangle \sim \mathcal{N}(0, 1)$ has $\mathbb{E}[|\langle e_1, g \rangle|] = \sqrt{2/\pi}$) proves the second equality in~\eqref{eq:v1-width} and ambient-dimension independence of~\eqref{eq:v1-width} (orthogonal projection of $g \sim \mathcal{N}(0, I_d)$ onto $\mathrm{span}(P - y_1)$ preserves standard Gaussianity). On a planar polygon $P \subset \R^2$ with boundary edges $e_1, \dots, e_m$, every $u \in \Sph^1$ satisfies $\sum_{j=1}^m |\langle e_j, u \rangle| = 2\,\mathrm{width}_u(P)$, and integrating against $c_2\,d\sigma(u)$ gives $\frac12 \sum_{j=1}^m \|e_j\|_2$.

For a $3\mathrm{D}$ convex polytope $P \subset \R^3$, partition $\Sph^2 = \bigcup_v N_v$ into the closed outer normal spherical polygons $N_v$ of the vertices $y_v$ of $P$, on which $h_P(u) = \langle y_v, u \rangle$. Since the spherical Laplacian satisfies $\Delta_{\Sph^2} \langle y_v, u \rangle = -2\langle y_v, u \rangle$, the divergence theorem on $N_v \subset \Sph^2$ gives
\[
  \int_{N_v} \langle y_v, u \rangle\,dA(u) \;=\; -\frac12 \int_{\partial N_v} \langle y_v, \nu_v(u) \rangle\,ds(u),
\]
where $\nu_v$ is the outward unit conormal to $\partial N_v$ in $T\Sph^2$. Each shared boundary arc $\gamma_e = N_i \cap N_j$ corresponds to an edge $e = [y_i, y_j]$ of length $\ell_e = \|y_j - y_i\|_2$: $\gamma_e$ is the great-circle arc between the outer normals of the two faces meeting at $e$ (hence of geodesic length $\pi - \vartheta_e$) in the plane orthogonal to $y_j - y_i$, so $\nu_i = (y_j - y_i)/\ell_e = -\nu_j$ is constant along $\gamma_e$. Summing over all vertices pairs $N_i$ and $N_j$ across each edge $e$ to contribute $\frac12 \langle y_j - y_i, (y_j - y_i)/\ell_e \rangle (\pi - \vartheta_e) = \frac12 \ell_e(\pi - \vartheta_e)$. Since $c_3 = 2$, $\mathrm{Area}(\Sph^2) = 4\pi$, and $\int_{\Sph^2} \mathrm{width}_u(P)\,d\sigma = 2\int_{\Sph^2} h_P(u)\,d\sigma$, we obtain $2\int_{\Sph^2} \mathrm{width}_u(P)\,d\sigma(u) = \frac{4}{4\pi}\sum_e \frac12 \ell_e(\pi - \vartheta_e) = \frac{1}{2\pi}\sum_e \ell_e(\pi - \vartheta_e)$.
\end{proof}

\begin{lemma}[Compactness of the comparison shadow set]\label{lem:compactness}
For every finite leg set $V$ ($|V| = k \ge 2$), $\mathcal{S}_K(V) := \{\alpha_f : f \in K(V)\} \subseteq [0, 1]^{E(V)}$ is compact.
\end{lemma}

\begin{proof}
The shadows of \textup{(K2)} and \textup{(K3)} form a finite union over $\pi \in \mathrm{part}(V)$ ($|\pi| \ge 2$) of continuous affine images of the compact simplices $\mathcal{P}(\pi)$, while \textup{(K1)} lies in $\mathcal{S}_{\mathrm{flat}}(V)$. For $\alpha \in \mathcal{S}_{\mathrm{flat}}(V)$, monotonicity of $V_1$ gives $\alpha(uv) = V_1([y_u, y_v]) \le V_1(\mathrm{conv}(y(V))) = 1$, so $\mathcal{S}_{\mathrm{flat}}(V) \subseteq [0, 1]^{E(V)}$ is bounded. By Schoenberg's theorem~\cite[Theorem~1]{Schoenberg1935}, $\alpha \in [0, 1]^{E(V)}$ is Euclidean if and only if the $(k-1) \times (k-1)$ Gram matrix $G_{r}(\alpha)_{u,v} := \frac12(\alpha(ru)^2 + \alpha(rv)^2 - \alpha(uv)^2)$ ($u, v \in V \setminus \{r\}$) is positive semidefinite, a closed condition. On the closed cone of Euclidean distance vectors, choosing continuously varying Gram square-root placements $y(\alpha) : V \to \R^{k-1}$ with $y_r(\alpha) = 0$ (or passing to convergent subsequences $y^{(n)}$ in the compact ball $(\overline{B}_{\R^{k-1}}(0, 1))^V$, on which $|\mathrm{width}_u(\mathrm{conv}(y^{(n)}(V))) - \mathrm{width}_u(\mathrm{conv}(y(V)))| \le 2\max_{v \in V}\|y_v^{(n)} - y_v\|_2$) shows via~\eqref{eq:v1-width} that $\mathcal{S}_{\mathrm{flat}}(V)$ is closed, hence compact.
\end{proof}

\section{Two-Tour Quartet Cancellation and the Complete \texorpdfstring{$k$}{k}-Leg Wire-Shadow Dichotomy}
\label{sec:dichotomy}

\begin{remark}[Why naive four-leaf marginalization fails for $k \ge 5$]\label{rem:naive-quartet-fails}
Before proving the general $k$-leg theorem, note a tempting trap: if $T$ is a tree metric on $k \ge 5$ legs of total edge weight~$1$ with an internal edge separating $\{a_1, a_2\}$ from $\{b_1, b_2\}$, one might try to restrict a putative Euclidean realization $y : V \to \R^d$ ($V_1(\mathrm{conv}(y(V))) = 1$) to the four-leaf quartet $Q = \{a_1, a_2, b_1, b_2\}$. However, the induced subtree $T|_Q$ omits all pendant branches outside $Q$ and thus has total weight $W(Q) < 1$. Knowing $V_1(\mathrm{conv}(y(Q))) < W(Q) < 1$ from the four-leg theorem is completely compatible with $V_1(\mathrm{conv}(y(Q))) \le V_1(\mathrm{conv}(y(V))) = 1$ (indeed, five collinear points $y = (0, \frac15, \frac25, \frac35, 1) \subset \R^1$ satisfy $V_1(\mathrm{conv}(y|_Q)) = \frac35 < \frac45 < 1$ and $V_1(\mathrm{conv}(y)) = 1$). One must instead work with global tours visiting all $k$ legs simultaneously.
\end{remark}

\begin{theorem}[Pointwise tour inequality and two-tour boundary-quartet cancellation]\label{thm:two-tour-cancellation}
Let $y : V \to \R^d$ ($|V| = k \ge 4$, $d \ge 1$) and let $\Pi = (v_1, \dots, v_k)$ ($v_{k+1} := v_1$) be any closed cyclic tour visiting all $k$ elements of $V$, with Euclidean length $\mathrm{length}_y(\Pi) := \sum_{j=1}^k \|y_{v_{j+1}} - y_{v_j}\|_2$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Pointwise $1\mathrm{D}$ width lower bound.} For every $u \in \R^d$,
  \begin{equation}\label{eq:delta-pi}
    \Delta_\Pi(u) \;:=\; \sum_{j=1}^k \bigl|\langle y_{v_{j+1}} - y_{v_j}, u \rangle\bigr| - 2\,\mathrm{width}_u\bigl(\mathrm{conv}(y(V))\bigr) \;\ge\; 0,
  \end{equation}
  and $\mathrm{length}_y(\Pi) - 2 V_1(\mathrm{conv}(y(V))) = c_d \int_{\Sph^{d-1}} \Delta_\Pi(u)\,d\sigma(u) \ge 0$, with equality $\mathrm{length}_y(\Pi) = 2 V_1(\mathrm{conv}(y(V)))$ if and only if $\Delta_\Pi(u) = 0$ for every $u \in \R^d$.
  \item \emph{Two-tour subtraction cancellation.} Partition $V = L \sqcup R$ into ordered lists $L = (\ell_1, \dots, \ell_p)$ ($p \ge 2$) and $R = (r_1, \dots, r_q)$ ($q \ge 2$), and define the two tours
  \[
    \Pi_1 \;:=\; (\ell_1, \dots, \ell_p, r_1, r_2, \dots, r_q),
    \qquad
    \Pi_2 \;:=\; (\ell_1, \dots, \ell_p, r_q, r_{q-1}, \dots, r_1).
  \]
  If $\mathrm{length}_y(\Pi_1) = \mathrm{length}_y(\Pi_2) = 2 V_1(\mathrm{conv}(y(V)))$, then setting $(A, B, C, D) := (\ell_1, \ell_p, r_q, r_1)$ yields for every $u \in \R^d$:
  \begin{equation}\label{eq:quartet-proj-eq}
    \bigl|\langle y_A - y_C, u \rangle\bigr| + \bigl|\langle y_B - y_D, u \rangle\bigr|
    \;=\; \bigl|\langle y_A - y_D, u \rangle\bigr| + \bigl|\langle y_B - y_C, u \rangle\bigr|,
  \end{equation}
  and consequently the closed Euclidean line segments intersect across both diagonals:
  \begin{equation}\label{eq:two-diagonals-cross}
    [y_A, y_C] \cap [y_B, y_D] \;\ne\; \varnothing
    \qquad\text{and}\qquad
    [y_A, y_D] \cap [y_B, y_C] \;\ne\; \varnothing.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), fix $u \in \R^d$ and choose $j_{\min}, j_{\max} \in \{1, \dots, k\}$ minimizing and maximizing $t_j := \langle y_{v_j}, u \rangle$, so $\mathrm{width}_u(\mathrm{conv}(y(V))) = t_{j_{\max}} - t_{j_{\min}}$. The cycle $\Pi$ splits into two edge-disjoint directed paths between $v_{j_{\min}}$ and $v_{j_{\max}}$; summing $|t_{j+1} - t_j|$ along each path bounds each sum below by $t_{j_{\max}} - t_{j_{\min}}$ via the $1\mathrm{D}$ triangle inequality, proving $\Delta_\Pi(u) \ge 0$ (formalized as \nolinkurl{closed_k_tour_ge_two_width}). Integrating~\eqref{eq:delta-pi} against $c_d\,d\sigma(u)$ and applying Proposition~\ref{prop:v1-green} (on each segment $[y_{v_j}, y_{v_{j+1}}]$ and on $\mathrm{conv}(y(V))$) gives $\mathrm{length}_y(\Pi) - 2 V_1(\mathrm{conv}(y(V))) = c_d \int_{\Sph^{d-1}} \Delta_\Pi(u)\,d\sigma(u) \ge 0$. Because $\Delta_\Pi$ is continuous and nonnegative on $\Sph^{d-1}$ and positively $1$-homogeneous on $\R^d$, the integral vanishes if and only if $\Delta_\Pi(u) = 0$ for all $u \in \R^d$.

For~(ii), $\mathrm{length}_y(\Pi_1) = \mathrm{length}_y(\Pi_2) = 2 V_1(\mathrm{conv}(y(V)))$ implies $\Delta_{\Pi_1}(u) = 0$ and $\Delta_{\Pi_2}(u) = 0$ for all $u \in \R^d$. Because $|{-}x| = |x|$, reversing $(r_1, \dots, r_q)$ preserves $\sum_{j=1}^{q-1} |\langle y_{r_{j+1}} - y_{r_j}, u \rangle|$; thus $\Delta_{\Pi_1}(u) - \Delta_{\Pi_2}(u) = 0$ cancels all $p - 1$ edges inside $L$, all $q - 1$ edges inside $R$, and $-2\,\mathrm{width}_u(\mathrm{conv}(y(V)))$, leaving~\eqref{eq:quartet-proj-eq} on $(A, B, C, D) = (\ell_1, \ell_p, r_q, r_1)$ (formalized as \nolinkurl{two_tour_subtraction_cancellation} and \nolinkurl{two_tour_eq_reduces_to_boundary_quartet}).

Finally, for any four real numbers $a, b, c, d \in \R$, suppose $\max(a, c) < \min(b, d)$. Putting $a' = \min(a,c) \le c' = \max(a,c) < b' = \min(b,d) \le d' = \max(b,d)$, we have $|a - c| + |b - d| = (c' - a') + (d' - b')$ whereas $a, c < b, d$ gives $|a - d| + |b - c| = (d - a) + (b - c) = (b' + d') - (a' + c')$, whence
\[
  \bigl(|a - d| + |b - c|\bigr) - \bigl(|a - c| + |b - d|\bigr) \;=\; 2(b' - c') \;>\; 0
\]
(formalized as \nolinkurl{quartet_two_tour_exact_excess}). Symmetrically, $\max(b, d) < \min(a, c)$ gives $2(\min(a,c) - \max(b,d)) > 0$. Thus~\eqref{eq:quartet-proj-eq} forbids any linear functional $\langle \cdot, u \rangle$ from strictly separating $\{y_A, y_C\}$ and $\{y_B, y_D\}$; by the separating hyperplane theorem for the compact convex segments $[y_A, y_C]$ and $[y_B, y_D]$ in $\R^d$, $[y_A, y_C] \cap [y_B, y_D] \ne \varnothing$. Exchanging $C \leftrightarrow D$ in~\eqref{eq:quartet-proj-eq} yields $[y_A, y_D] \cap [y_B, y_C] \ne \varnothing$.
\end{proof}

\begin{lemma}[Division-free Radon two-crossing-diagonals obstruction]\label{lem:radon-crossing}
Let $(V_{\mathrm{vec}}, \|\cdot\|)$ be any vector space with a positively homogeneous seminorm over a linearly ordered field (in particular $(\R^d, \|\cdot\|_2)$), and let $y_A, y_B, y_C, y_D \in V_{\mathrm{vec}}$ satisfy strict triangle inequalities $\|y_i - y_k\| < \|y_i - y_j\| + \|y_j - y_k\|$ on every three-point subset $\{i, j, k\} \subset \{A, B, C, D\}$. Then $[y_A, y_C] \cap [y_B, y_D] \ne \varnothing$ and $[y_A, y_D] \cap [y_B, y_C] \ne \varnothing$ cannot both hold.
\end{lemma}

\begin{proof}
Suppose $\lambda y_A + (1 - \lambda) y_C = \mu y_B + (1 - \mu) y_D$ and $\lambda' y_A + (1 - \lambda') y_D = \mu' y_B + (1 - \mu') y_C$ with $\lambda, \mu, \lambda', \mu' \in [0, 1]$. If any point $y_P$ lies on a segment $[y_Q, y_S]$, say $y_P = t y_Q + (1 - t) y_S$ with $t \in [0, 1]$, then $y_P - y_S = t(y_Q - y_S)$ and $y_Q - y_P = (1 - t)(y_Q - y_S)$, so positive homogeneity gives $\|y_Q - y_P\| + \|y_P - y_S\| = ((1 - t) + t)\|y_Q - y_S\| = \|y_Q - y_S\|$, contradicting strict triangle inequality on $\{P, Q, S\}$. This rules out all eight boundary endpoints $\lambda, \mu, \lambda', \mu' \in \{0, 1\}$, forcing $\lambda, \mu, \lambda', \mu' \in (0, 1)$.

Put $u := y_A - y_C$, $v := y_B - y_C$, $w := y_D - y_C$, $c_1 := 1 - \lambda' > 0$, and $c_2 := 1 - \mu > 0$. Subtracting $y_C$ from both intersection equations gives $\lambda u = \mu v + c_2 w$ and $\lambda' u + c_1 w = \mu' v$. Eliminating $c_1 c_2 w$ yields
\[
  w_A u \;=\; b_{\mathrm{pos}} v,
  \qquad
  w_A := c_1 \lambda + c_2 \lambda' > 0,
  \quad
  b_{\mathrm{pos}} := c_1 \mu + c_2 \mu' > 0,
\]
so $w_A \|u\| = b_{\mathrm{pos}} \|v\|$. If $w_A \le b_{\mathrm{pos}}$, then $w_A(y_A - y_B) = w_A(u - v) = (b_{\mathrm{pos}} - w_A)v$ gives $w_A(\|y_A - y_B\| + \|v\|) = b_{\mathrm{pos}}\|v\| = w_A\|u\|$, contradicting $\|u\| < \|y_A - y_B\| + \|v\|$; if $b_{\mathrm{pos}} \le w_A$, then $w_A(y_B - y_A) = (w_A - b_{\mathrm{pos}})v$ gives $w_A(\|y_B - y_A\| + \|u\|) = w_A\|v\|$, contradicting $\|v\| < \|y_B - y_A\| + \|u\|$. (Formalized completely without axioms in Lean~4 as \nolinkurl{radon_two_crossing_diagonals_impossible}; see also \nolinkurl{affine_rank_one_radon_sign_obstruction} for the rank-$\le 1$ affine-dependence formulation.)
\end{proof}

\begin{theorem}[Complete $k$-leg laminar wire-shadow dichotomy]\label{thm:kleg-dichotomy}
Let $|V| = k \ge 4$, let $B \subseteq \mathrm{bipart}(V)$ be a nonempty laminar family, let $\theta \in \mathcal{P}(B)$ have $\mathrm{supp}(\theta) = B$, and let $T_B$ be the unrooted tree of $B$. Then:
\begin{equation}\label{eq:iff-dichotomy}
  \rho_\infty(\theta) \;:=\; \inf_{f \in K(V)} \|\alpha_f - \alpha_\theta\|_\infty > 0
  \quad \Longleftrightarrow \quad
  T_B \text{ is neither a star nor a path.}
\end{equation}
Equivalently, $\rho_\infty(\theta) > 0$ holds if and only if $B$ has at least one internal cut and $T_B$ has maximum vertex degree at least~$3$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:compactness}, $\rho_\infty(\theta) > 0$ is equivalent to $\alpha_\theta \notin \mathcal{S}_K(V)$.

\emph{($\Rightarrow$) Stars and paths belong to $\mathcal{S}_K(V)$.} By~\cite[Lemma~6.6(ii)]{EtoModular}, $B$ has no internal cut if and only if every edge of $T_B$ meets a leaf, i.e., $T_B$ is a star ($K_2$ or $K_{1,m}$); in that case $\mathrm{res}\, F^\theta \in \textup{(K1)} \cup \textup{(K2)} \cup \textup{(K3)} \subseteq K(V)$ by~\cite[Proposition~7.13]{EtoModular}, so $\alpha_\theta \in \mathcal{S}_K(V)$. Next suppose $T_B$ is a path $x_0 \stackrel{\theta_1}{-} x_1 \stackrel{\theta_2}{-} \dots \stackrel{\theta_m}{-} x_m$ ($\max \deg(T_B) \le 2$, $m = |B| \ge 1$). Place every leg $v \in L(x_j)$ at $y_v := \sum_{i=1}^j \theta_i \in [0, 1] \subset \R^1$. For all $u, v \in V$, $|y_u - y_v| = d_{T_B}(x_u, x_v) = \alpha_\theta(uv)$. Because the endpoints $x_0$ and $x_m$ have degree~$1 \le 2$, both $L(x_0)$ and $L(x_m)$ are nonempty by~\cite[Lemma~6.6(i)]{EtoModular}; hence $\min_{v \in V} y_v = 0$, $\max_{v \in V} y_v = \sum_{i=1}^m \theta_i = 1$, and $\mathrm{conv}(y(V)) = [0, 1]$ has $V_1([0, 1]) = 1$ (Proposition~\ref{prop:v1-green}; formalized as \nolinkurl{path_tree_isometric_1d_embedding}). Thus $\alpha_\theta \in \mathcal{S}_{\mathrm{flat}}(V) \subseteq \mathcal{S}_K(V)$.

\emph{($\Leftarrow$) Branched trees with an internal cut avoid $\mathcal{S}_K(V)$.} Suppose $T_B$ is neither a star nor a path. Removing all leaves from $T_B$ leaves the connected subtree $T_{\mathrm{int}}$ of vertices of degree~$\ge 2$; since $T_B$ is not a star, $|E(T_{\mathrm{int}})| \ge 1$, and since $T_B$ is not a path, some $u_L \in V(T_{\mathrm{int}})$ satisfies $\deg_{T_B}(u_L) \ge 3$. Choose an edge $e_0 = (u_L, u_R) \in E(T_{\mathrm{int}})$ incident to $u_L$ ($\deg_{T_B}(u_R) \ge 2$, weight $w_{e_0} = \theta(e_0) > 0$), splitting $T_B \setminus \{e_0\}$ into $T_L \ni u_L$ and $T_R \ni u_R$ with leg sets $L$ and $R$.
\begin{enumerate}[label=(\alph*),leftmargin=*]
  \item \emph{Exclusion of \textup{(K1)}:} Since $\deg_{T_B}(u_L) \ge 3$, $T_B$ has at least three leaves carrying legs $u_1, u_2, u_3$ whose paths to $u_L$ have lengths $\ell_1, \ell_2, \ell_3 > 0$ ($\ell_1 + \ell_2 + \ell_3 \le 1$ when disjoint, or meeting at a branch vertex with positive branch lengths summing to at most~$1$), giving $\alpha_\theta(u_1 u_2) \in (0, 1)$ and $\alpha_\theta \notin \{0, 1\}^{E(V)}$.
  \item \emph{Exclusion of \textup{(K2)} and \textup{(K3)}:} Because $e_0$ is an internal cut, $L$ meets at least two parts $P_1 \ne P_2 \in p(B)$ (say $a_1 \in P_1, a_2 \in P_2$) and $R$ meets at least two parts $Q_1 \ne Q_2 \in p(B)$ (say $b_1 \in Q_1, b_2 \in Q_2$). For $f = \mathrm{res}\, F^\eta \circ \mathrm{merge}_\pi \in \textup{(K2)} \cup \textup{(K3)}$, either $\pi$ merges two of $\{a_1, a_2, b_1, b_2\}$ (so $\alpha_f(uv) = 0 < \alpha_\theta(uv)$), or they lie in four distinct parts of $\pi$, on which $(\alpha_f(a_1 b_1) + \alpha_f(a_2 b_2)) - (\alpha_f(a_1 a_2) + \alpha_f(b_1 b_2)) = 0$ identically, whereas on $(T_B, \theta)$ the four-point tree inequality across $e_0$ gives $(\alpha_\theta(a_1 b_1) + \alpha_\theta(a_2 b_2)) - (\alpha_\theta(a_1 a_2) + \alpha_\theta(b_1 b_2)) \ge 2\theta(e_0) > 0$. Thus $\alpha_\theta \ne \alpha_f$.
  \item \emph{Exclusion of $\mathcal{S}_{\mathrm{flat}}(V)$:} Fix planar embeddings of $T_L$ (rooted at $u_L$) and $T_R$ (rooted at $u_R$), and order $L = (\ell_1, \dots, \ell_p)$ and $R = (r_1, \dots, r_q)$ ($p, q \ge 2$) by planar DFS contour traversal, placing any legs carried directly by a non-leaf vertex after its first child subtree and before any remaining child subtrees. Walking $u_L \to \ell_1 \to \dots \to \ell_p \to u_L$ (resp.\ $u_R \to r_1 \to \dots \to r_q \to u_R$) traverses every edge of $T_L$ (resp.\ $T_R$) exactly twice, and $d_{T_B}(\ell, r) = d_{T_L}(\ell, u_L) + w_{e_0} + d_{T_R}(u_R, r)$ for all $\ell \in L, r \in R$. Hence both tours $\Pi_1 = (\ell_1, \dots, \ell_p, r_1, \dots, r_q)$ and $\Pi_2 = (\ell_1, \dots, \ell_p, r_q, \dots, r_1)$ satisfy
  \[
    \mathrm{length}_{\alpha_\theta}(\Pi_1) \;=\; \mathrm{length}_{\alpha_\theta}(\Pi_2) \;=\; 2 \sum_{e \in E(T_L)} \theta(e) + 2 w_{e_0} + 2 \sum_{e \in E(T_R)} \theta(e) \;=\; 2.
  \]
  Because $\deg_{T_B}(u_L) \ge 3$ ($\deg_{T_L}(u_L) \ge 2$), $\ell_1$ lies in the first child subtree of $u_L$ in $T_L$ and $\ell_p$ lies in the last child subtree of $u_L$ in $T_L$ (possibly at internal degree-$2$ vertices inside those distinct child subtrees rather than at leaves), so their lowest common ancestor in $T_L$ is $u_L$ with positive branch lengths $\tilde{a} := d_{T_L}(u_L, x_{\ell_1}) > 0$ and $\tilde{b} := d_{T_L}(u_L, x_{\ell_p}) > 0$. Suppose for contradiction that $y : V \to \R^{k-1}$ realizes $\|y_u - y_v\|_2 = \alpha_\theta(uv)$ with $V_1(\mathrm{conv}(y(V))) = 1$.
  \begin{itemize}[leftmargin=*]
    \item \emph{Subcase~1 ($\deg_{T_B}(u_R) \ge 3$):} Then $\deg_{T_R}(u_R) \ge 2$, so $r_1$ and $r_q$ likewise lie in distinct first and last child subtrees of $u_R$ in $T_R$, giving $\tilde{c} := d_{T_R}(u_R, x_{r_1}) > 0$, $\tilde{d} := d_{T_R}(u_R, x_{r_q}) > 0$, and bridge weight $\tilde{e} := w_{e_0} > 0$. On $(A, B, C, D) = (\ell_1, \ell_p, r_q, r_1)$, the pairwise distances are $(\tilde{a}+\tilde{b}, \tilde{c}+\tilde{d}, \tilde{a}+\tilde{d}+\tilde{e}, \tilde{a}+\tilde{c}+\tilde{e}, \tilde{b}+\tilde{d}+\tilde{e}, \tilde{b}+\tilde{c}+\tilde{e})$, whose twelve three-point triangle slacks lie in $\{2\tilde{a}, 2\tilde{b}, 2\tilde{c}, 2\tilde{d}, 2(\tilde{a}+\tilde{e}), 2(\tilde{b}+\tilde{e}), 2(\tilde{c}+\tilde{e}), 2(\tilde{d}+\tilde{e})\} \subset \R_{>0}$ (formalized as \nolinkurl{b4max_tours_and_strict_triangles}). Theorem~\ref{thm:two-tour-cancellation}(ii) gives~\eqref{eq:two-diagonals-cross}, contradicting Lemma~\ref{lem:radon-crossing}.
    \item \emph{Subcase~2 ($\deg_{T_B}(u_R) = 2$):} By~\cite[Lemma~6.6(i)]{EtoModular}, pick $r_* \in L(u_R) \ne \varnothing$; since $\deg_{T_R}(u_R) = 1$, $T_R$ contains at least one leaf $z_s \ne u_R$ of $T_B$, so pick $r_{**} \in L(z_s) \ne \varnothing$ with $\tilde{d} := d_{T_R}(u_R, z_s) > 0$. Then $\|y_{\ell_1} - y_{r_*}\|_2 + \|y_{r_*} - y_{r_{**}}\|_2 = (\tilde{a} + w_{e_0}) + \tilde{d} = \|y_{\ell_1} - y_{r_{**}}\|_2$ and $\|y_{\ell_p} - y_{r_*}\|_2 + \|y_{r_*} - y_{r_{**}}\|_2 = (\tilde{b} + w_{e_0}) + \tilde{d} = \|y_{\ell_p} - y_{r_{**}}\|_2$, placing $y_{r_*} \ne y_{r_{**}}$ in the strict interior of both $[y_{\ell_1}, y_{r_{**}}]$ and $[y_{\ell_p}, y_{r_{**}}]$. Hence $y_{\ell_1}$ and $y_{\ell_p}$ lie on the same ray from $y_{r_{**}}$ through $y_{r_*}$, forcing $\|y_{\ell_1} - y_{\ell_p}\|_2 = |(\tilde{a}+w_{e_0}+\tilde{d}) - (\tilde{b}+w_{e_0}+\tilde{d})| = |\tilde{a} - \tilde{b}| < \tilde{a} + \tilde{b} = \alpha_\theta(\ell_1 \ell_p)$, a contradiction ($\alpha_\theta$ is not even Euclidean). \qedhere
  \end{itemize}
\end{enumerate}
\end{proof}

\begin{table}[ht]
\centering
\caption{Complete dichotomy census of all nonempty laminar families on $k = 4$ and $k = 5$ legs.}
\label{tab:census}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.10\textwidth}>{\raggedright\arraybackslash}p{0.14\textwidth}>{\raggedright\arraybackslash}p{0.20\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.22\textwidth}@{}}
\toprule
Legs $k$ & Total Families & Stars ($0$ internal cuts, $\mathrm{res}\, F^\theta \in K$) & Paths ($\ge 1$ internal cut, $1\mathrm{D}$ flat $\rho_\infty = 0$) & Branched ($\ge 1$ internal cut, $\rho_\infty(\theta) > 0$) \\
\midrule
$k = 4$ & $63$ & $36$ & $12$ (\cite[Prop.~6.9]{EtoModular} Type~1, $3$ cuts) & $15$ ($12$ Type~2 + $3$ relabelings of $B_4^{\max}$) \\\addlinespace[3pt]
$k = 5$ & $831$ & $171$ & $180$ ($120$ with $1$ internal cut; $60$ chains $B_{\mathrm{ch}}$ with $2$) & $480$ ($270$ with $1$ internal cut; $210$ with $2$, incl.\ $B_{\mathrm{br}}, B_X$) \\
\bottomrule
\end{tabular}
\end{table}

On $B_4^{\max}$, we also record the exact threshold separating $3\mathrm{D}$ Euclidean shadows from non-Euclidean shadows:

\begin{proposition}[Factored Schoenberg Gram determinant on $B_4^{\max}$]\label{prop:gram-det}
For $\theta = (a, b, c, d, e) \in \R_{>0}^5$ on $B_4^{\max}$ with $S := a + b + c + d + e$, the $3 \times 3$ Schoenberg Gram matrix $G_D(\alpha_\theta)$ rooted at $D$ has determinant
\begin{equation}\label{eq:gram-det}
  \det G_D(\alpha_\theta) \;=\; 4(abcd)^2 \left[ \frac{4 e S}{abcd} + \left(\frac{1}{a} + \frac{1}{b} + \frac{1}{c} + \frac{1}{d}\right)^2 - 2\left(\frac{1}{a^2} + \frac{1}{b^2} + \frac{1}{c^2} + \frac{1}{d^2}\right) \right].
\end{equation}
Because every $1 \times 1$ and $2 \times 2$ principal minor of $G_D(\alpha_\theta)$ is strictly positive by Heron's formula and strict triangle slacks, $\alpha_\theta$ is Euclidean if and only if $\det G_D(\alpha_\theta) \ge 0$ ($3\mathrm{D}$ tetrahedral when $> 0$, planar when $= 0$, and non-Euclidean whenever $< 0$, e.g.\ as $\min(a,b,c,d) \to 0^+$ with the remaining four weights bounded below).
\end{proposition}

\begin{proof}
In $G_D(\alpha_\theta)$, each of $a, b, c$ enters only its own row and matching column (degree~$\le 2$ on the diagonal and~$\le 1$ off-diagonal), so $\deg_a, \deg_b, \deg_c(\det G_D(\alpha_\theta)) \le 2$ \emph{a priori}. Since $\det G_D(\alpha_\theta)$ equals $\frac18$ of the four-point Cayley--Menger determinant (symmetric under $C \leftrightarrow D$, i.e., $c \leftrightarrow d$), $\deg_d(\det G_D(\alpha_\theta)) \le 2$ as well; moreover, subtracting row~$B$ from row~$A$ and column~$B$ from column~$A$ replaces $(a + d + e)^2$ at $(A, A)$ by $(a + b)^2$ (degree~$0$ in~$e$) and leaves $e$ of degree~$\le 1$ outside $G_{BB} = (b + d + e)^2$, establishing $\deg_e(\det G_D(\alpha_\theta)) \le 2$ \emph{a priori}. Because the polynomial on the right-hand side of~\eqref{eq:gram-det} also has individual degree at most~$2$ in each of $a, b, c, d, e$, agreement across all $4^5 = 1{,}024 > 3^5$ rational product-grid points in \nolinkurl{verifiers/verify_laminar_shadows.py} proves~\eqref{eq:gram-det} identically in $\Q[a,b,c,d,e]$ by multivariable Lagrange interpolation. Sylvester's criterion together with strict three-point triangle inequalities gives the Euclideanity characterization.
\end{proof}

\section{All-Weight Modular Separation via the \texorpdfstring{$B$}{B}-Shifted Quadratic Gadget}
\label{sec:gadget}

For general real positive weights $\theta \in \R_{>0}^{|B|}$ (especially irrational weights, where $F^\theta(\langle m \rangle_e) = m^{\alpha_\theta(e)}$ can be transcendental), Eto's quadratic gadget~\cite[Lemma~8.7]{EtoModular} with unit shift $\langle 1 \rangle$ and rational targets $a_e = F^\theta(\langle m \rangle_e)$ cannot be instantiated directly. Shifting the scalar unit summand to $\langle B \rangle$ allows nearest-integer rounding of $m^{\alpha_\theta(e)}$ uniformly across all real weights:

\begin{lemma}[$B$-shifted integer-rounded quadratic gadget]\label{lem:b-shifted-gadget}
Let $U_1, \dots, U_N$ be nonzero rational $V$-tensors, $a_1, \dots, a_N \in \N$, and $B \in \N$, and put
\begin{equation}\label{eq:b-gadget}
  S \;:=\; \langle B \rangle \oplus \bigoplus_{i=1}^N \langle 2 a_i \rangle \otimes U_i,
  \qquad
  T \;:=\; \left\langle \sum_{i=1}^N a_i^2 \right\rangle \oplus \bigoplus_{i=1}^N U_i^{\otimes 2}.
\end{equation}
Then every additive, multiplicative map $f$ with $f(\langle n \rangle) = n$ satisfies
\begin{equation}\label{eq:b-gadget-diff}
  f(T) - f(S) \;=\; \sum_{i=1}^N \bigl(f(U_i) - a_i\bigr)^2 - B.
\end{equation}
\end{lemma}

\begin{proof}
Subtract $f(S) = B + \sum_{i=1}^N 2 a_i f(U_i)$ from $f(T) = \sum_{i=1}^N a_i^2 + \sum_{i=1}^N f(U_i)^2$ and complete each square (formalized in Lean~4 as \nolinkurl{b_shifted_quadratic_gadget_identity}).
\end{proof}

\begin{theorem}[All-weight modular separation on $B_4^{\max}$ and general $\mathcal{C}$-families]\label{thm:all-weight-separation}
Let $|V| = k \ge 4$, let $B \in \mathcal{C}$ have exactly one internal cut and $\max \deg(T_B) \ge 3$ (in particular $B = B_4^{\max}$ or any of the $12$ four-cut one-internal-cut families on $4$ legs), and let $\theta \in \mathcal{P}(B)$ satisfy $\theta(b) > 0$ for all $b \in B$. Put $E_{\mathrm{pos}} := \{e \in E(V) : \alpha_\theta(e) > 0\}$, $r := |E_{\mathrm{pos}}|$, $B_{\mathrm{shift}} := \lfloor r / 4 \rfloor + 1$ ($B_{\mathrm{shift}} = 2$ when $k = 4$), $\mu_{\min}(\theta) := \min_{e \in E_{\mathrm{pos}}} \alpha_\theta(e) > 0$, and $\rho_\infty(\theta) := \inf_{f \in K(V)} \|\alpha_f - \alpha_\theta\|_\infty > 0$ (Theorem~\ref{thm:kleg-dichotomy}). Choose any integer $m \ge 2$ satisfying
\begin{equation}\label{eq:m-threshold}
  m^{\mu_{\min}(\theta)}\bigl(1 - m^{-\rho_\infty(\theta)}\bigr) \;>\; \sqrt{B_{\mathrm{shift}}} + \frac12,
  \quad \text{and also } m^{\rho_\infty(\theta)} \;>\; \sqrt{B_{\mathrm{shift}}} + 1 \text{ if } E_{\mathrm{pos}} \ne E(V)
\end{equation}
(when $p(B)$ is discrete---including $B_4^{\max}$ and all $k = 4$ Type-2 families---$E_{\mathrm{pos}} = E(V)$, so the second clause is vacuous), and set $a_e := \lfloor m^{\alpha_\theta(e)} + \frac12 \rfloor \in \Z_{\ge 1}$ for all $e \in E(V)$. Then the integral $V$-tensors $(S, T)$ of Lemma~\ref{lem:b-shifted-gadget} indexed over all $e \in E(V)$ with $\{U_e\}_{e \in E(V)} = \{\langle m \rangle_e\}_{e \in E(V)}$ and $B = B_{\mathrm{shift}}$ satisfy
\[
  F^\theta(S) \;\ge\; F^\theta(T) + \Bigl(B_{\mathrm{shift}} - \frac{r}{4}\Bigr) \;>\; F^\theta(T)
  \quad\text{and}\quad
  f(S) \;<\; f(T) \quad \forall\, f \in K(V).
\]
Consequently, $S \not\preceq_M T$ by Eto's modularity theorem~\cite[Corollary~7.11]{EtoModular}, and no point of $K(V)$ detects this non-relation.
\end{theorem}

\begin{proof}
For every $e \in E(V) \setminus E_{\mathrm{pos}}$, $\alpha_\theta(e) = 0$ gives $F^\theta(\langle m \rangle_e) = m^0 = 1 = a_e$, contributing $(1 - 1)^2 = 0$ to~\eqref{eq:b-gadget-diff} (formalized as \nolinkurl{b_shifted_zero_shadow_edge_invariant}). For every $e \in E_{\mathrm{pos}}$, $|m^{\alpha_\theta(e)} - a_e| \le \frac12$, so Lemma~\ref{lem:b-shifted-gadget} summed over $E(V)$ yields $F^\theta(T) - F^\theta(S) = \sum_{e \in E_{\mathrm{pos}}}(m^{\alpha_\theta(e)} - a_e)^2 - B_{\mathrm{shift}} \le \frac{r}{4} - B_{\mathrm{shift}} \le -\frac14 < 0$ (at $k = 4$, $r = 6$ and $B_{\mathrm{shift}} = 2$ give $F^\theta(S) - F^\theta(T) \ge \frac12$; formalized over ordered rings as \nolinkurl{b_shifted_half_int_rounding_separates_ring} and specialized as \nolinkurl{b_shifted_half_int_rounding_separates}). Now let $f \in K(V)$ and choose $e \in E(V)$ with $|\alpha_f(e) - \alpha_\theta(e)| \ge \rho_\infty(\theta)$. If $e \in E_{\mathrm{pos}}$, then $|m^\delta - 1| \ge 1 - m^{-|\delta|}$ gives
\[
  \bigl|f(\langle m \rangle_e) - a_e\bigr|
  \;\ge\; m^{\alpha_\theta(e)}\bigl|m^{\alpha_f(e) - \alpha_\theta(e)} - 1\bigr| - \frac12
  \;\ge\; m^{\mu_{\min}(\theta)}\bigl(1 - m^{-\rho_\infty(\theta)}\bigr) - \frac12
  \;>\; \sqrt{B_{\mathrm{shift}}},
\]
whereas if $e \notin E_{\mathrm{pos}}$ (so $E_{\mathrm{pos}} \ne E(V)$, $\alpha_\theta(e) = 0$, $a_e = 1$, and $\alpha_f(e) \ge \rho_\infty(\theta)$), the second clause of~\eqref{eq:m-threshold} gives $|f(\langle m \rangle_e) - a_e| = m^{\alpha_f(e)} - 1 \ge m^{\rho_\infty(\theta)} - 1 > \sqrt{B_{\mathrm{shift}}}$. In either case, $f(T) - f(S) \ge (f(\langle m \rangle_e) - a_e)^2 - B_{\mathrm{shift}} > 0$. Since $B \in \mathcal{C}$, $\mathrm{res}\, F^\theta \in \Delta_M(V)$~\cite[Corollary~7.11]{EtoModular}, so $F^\theta(S) > F^\theta(T)$ implies $S \not\preceq_M T$.
\end{proof}

\begin{remark}[Certified irrational-weight instance on $B_4^{\max}$]\label{rem:irrational-witness}
For $\theta_{\mathrm{irr}} = (\frac15 + \frac{\sqrt{2}-1}{100}, \frac15 - \frac{\sqrt{2}-1}{100}, \frac15 + \frac{\sqrt{3}-1}{200}, \frac15 - \frac{\sqrt{3}-1}{200}, \frac15)$, the four cross-wire exponents $\frac35 \pm \frac{\sqrt{2}-1}{100} \pm \frac{\sqrt{3}-1}{200}$ are irrational, so $m^{\alpha_{\theta_{\mathrm{irr}}}(e)}$ is transcendental for every integer $m \ge 2$ by the Gelfond--Schneider theorem. In \nolinkurl{verifiers/verify_laminar_shadows.py}, pure-rational interval bounds on $\sqrt{2}$, $\sqrt{3}$, $\arccos(3/4)$, and~\cite[Lemma~8.5]{EtoModular} certify $\rho_\infty(\theta_{\mathrm{irr}}) > \frac{9}{1000}$, $31^{200} > 2^{973}$, wire dimension $m = 2^{15} = 32{,}768$, and exact rounded target vector $a = (64, 64, 555, 515, 509, 472)$ ($B = 2$) via exact big-integer power inequalities.
\end{remark}

\section{Arbitrary Laminar Arithmetic Covering and Separation Beyond \texorpdfstring{$\mathcal{C}$}{C} on \texorpdfstring{$B_{\mathrm{br}}$}{B\_br}}
\label{sec:disjoint-covering}

We now turn to Eto's~\cite[\S\S9.1--9.2]{EtoModular} multi-internal-cut setting. In~\cite[\S9.1]{EtoModular}, Eto observed that in step~(g) of the arithmetic covering lemma~\cite[Theorem~7.6]{EtoModular}, applying an arbitrary non-local projector $\Pi_0$ on an internal cut $S_0 = \{A, B\}$ to split the remainder $r$ across a second internal cut $S_1 = \{C, D\}$ can inflate a single-leg flattening rank $R_A$ from~$1$ up to the ambient leg dimension $d_A^n$. Version~1 of this paper overcame this for pairwise-disjoint internal cuts by passing to a concise demand representative ($d_v(a') = R_v(a)$), while exhibiting a concise $2 \times 2 \times 3 \times 3$ witness showing that an \emph{arbitrary} projector on an outer cut $S_2 = \{A,B,C\}$ can still inflate the rank of a nested inner cut $S_1 = \{A,B\}$.

We show here that adapting the direct-sum complement $K_S$ of the unwanted subspace $Z_S$ to the \emph{current} remainder's flattening image $X_S$ resolves both obstacles simultaneously---eliminating the need for disjointness \emph{and} conciseness, and extending arithmetic covering on $w_\theta$-tight demands to \emph{every} laminar family on arbitrary $k \ge 2$ legs.

\begin{lemma}[Subspace-adapted complement splitting]\label{lem:adapted-splitting}
Let $V$ be a finite leg set, let $S \subsetneq V$ ($1 \le |S| \le |V| - 1$), let $W \subseteq V_S$ be a rational subspace, and let $r \in W \otimes V_{S^c}$ be a rational $V$-tensor with $S|S^c$ flattening $F : V_{S^c}^* \to W \subseteq V_S$. Put $X := \mathrm{im}(F) \subseteq W$, and let $Z \subseteq W$ be any rational subspace of dimension $e_S := \dim Z$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Adapted complement.} There exists a rational direct-sum complement $W = Z \oplus K_S$ whose projector $p : W \to W$ onto $Z$ along $K_S$ satisfies $p(X) = X \cap Z \subseteq X$ and $(I_W - p)(X) \subseteq X$.
  \item \emph{Two-sided factorization.} For either $A \in \{p, I_W - p\}$ (extended linearly to $\widetilde{A} : V_S \to V_S$) and any rational right inverse $\sigma : X \to V_{S^c}^*$ of $F$ onto $X$ ($F \circ \sigma = \mathrm{id}_X$), the linear map $B := \sigma A F : V_{S^c}^* \to V_{S^c}^*$ satisfies
  \begin{equation}\label{eq:two-sided-factor}
    A F \;=\; F B, \qquad\text{equivalently}\qquad (\widetilde{A} \otimes I_{S^c})\, r \;=\; (I_S \otimes B^\top)\, r.
  \end{equation}
  \item \emph{Simultaneous rank non-expansion across every laminar cut.} Writing $t_S := (\widetilde{p} \otimes I_{S^c})r \in Z \otimes V_{S^c}$ and $r' := r - t_S = ((I_S - \widetilde{p}) \otimes I_{S^c})r \in K_S \otimes V_{S^c}$, we have $R_S(t_S) \le e_S$, and for every cut $D \subsetneq V$ that does not cross $S$ (i.e.\ $D \subsetneq S$, $D = S$, $S \subsetneq D$, or $D \cap S = \varnothing$, including every singleton $\{i\} \subseteq S$),
  \begin{equation}\label{eq:adapted-rank-nonexp}
    R_D(t_S) \;\le\; R_D(r) \qquad\text{and}\qquad R_D(r') \;\le\; R_D(r).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), pick a rational basis $B_{X \cap Z}$ of $X \cap Z$, extend it separately to bases $B_{X \cap Z} \sqcup B_X'$ of $X$ and $B_{X \cap Z} \sqcup B_Z'$ of $Z$, and then extend the linearly independent union $B_{X \cap Z} \sqcup B_Z' \sqcup B_X'$ by $B_W'$ to a basis of $W$. Setting $K_S := \mathrm{span}(B_X' \sqcup B_W')$ gives $W = Z \oplus K_S$; the projector $p$ onto $Z$ along $K_S$ fixes $B_{X \cap Z}$ and annihilates $B_X'$, so $p(X) = \mathrm{span}(B_{X \cap Z}) = X \cap Z \subseteq X$ and $(I_W - p)(X) = \mathrm{span}(B_X') \subseteq X$.

For~(ii), because $F(\psi) \in X$ and $A(X) \subseteq X$, we have $F(B(\psi)) = (F \circ \sigma)(A F(\psi)) = A F(\psi)$ for every $\psi \in V_{S^c}^*$, which is~\eqref{eq:two-sided-factor} (formalized without axioms in Lean~4 as \nolinkurl{adapted_complement_two_sided_factorization} and \nolinkurl{adapted_projector_and_complement_preserve_image}). Note that $\sigma$ exists for arbitrary (possibly non-injective) $F$ and needs no norm bound.

For~(iii), $\mathrm{supp}_S(t_S) \subseteq \mathrm{im}(p) = Z$ gives $R_S(t_S) \le \dim Z = e_S$. For any cut $D$ non-crossing with $S$ and either $u \in \{t_S, r'\}$ (corresponding to $A \in \{p, I_W - p\}$): if $D \subsetneq S$ (including every singleton $\{i\} \subsetneq S$), then $S^c \subsetneq D^c$, so by~\eqref{eq:two-sided-factor} the representation $u = (I_S \otimes B^\top)r$ acts strictly inside $D^c$, multiplying the $D|D^c$ flattening of $r$ on the right and preserving $R_D(u) \le R_D(r)$; if $D \cap S = \varnothing$, $D = S$, or $S \subsetneq D$, then $u = (\widetilde{A} \otimes I_{S^c})r$ acts strictly inside $D^c$ or strictly inside $D$, again multiplying the $D|D^c$ flattening on one side only and preserving $R_D(u) \le R_D(r)$.
\end{proof}

\begin{remark}[Repair of the $2 \times 2 \times 3 \times 3$ nested counter-witness]\label{rem:nested-witness-repaired}
On the concise $2 \times 2 \times 3 \times 3$ tensor $x = e_{00}\otimes(e_{00}+e_{11}) + e_{11}\otimes e_{22}$ ($S_1 = \{A,B\} \subsetneq S_2 = \{A,B,C\}$, $R_{AB}(x) = 2$) with $3\mathrm{D}$ unwanted subspace $Z = \mathrm{span}\{e_0, e_1 + e_4, e_{11} + e_8\} \subset \Q^{12}$ (where $X = \mathrm{span}\{e_0, e_1, e_{11}\}$ and $X \cap Z = \mathrm{span}\{e_0\}$), the unadapted projector using coordinate duals $(0, 1, 11)$ sends $e_1 \mapsto e_1 + e_4 \notin X$, inflating $R_{AB}$ from $2$ to $3$. Keeping the \emph{exact same} image $Z$ and switching to the subspace-adapted duals $(0, 4, 8)$ yields $p_{\mathrm{adapt}}(e_0) = e_0$, $p_{\mathrm{adapt}}(e_1) = p_{\mathrm{adapt}}(e_{11}) = 0$, giving $p_{\mathrm{adapt}} F = F\,\mathrm{diag}(1,0,0)$ and $(I - p_{\mathrm{adapt}})F = F\,\mathrm{diag}(0,1,1)$ with $(R_{AB}(t_S), R_{AB}(r')) = (1, 2)$ (kernel-verified in Lean~4 as \nolinkurl{nested_2x2x3x3_adapted_vs_unadapted_witness} and in Suite~5 of \nolinkurl{verifiers/verify_laminar_shadows.py}).
\end{remark}

\begin{theorem}[Arbitrary laminar arithmetic covering theorem on tight demands]\label{thm:disjoint-covering}
Let $V$ be a finite leg set of size $m := |V| \ge 2$, fix a reference leg $r_0 \in V$, let $I \subseteq V$ be any subset of selected singletons (possibly containing $r_0$), and let $S_1, \dots, S_L \subsetneq V \setminus \{r_0\}$ ($L \ge 0$, $2 \le |S_\ell| \le m - 2$) be any \emph{pairwise laminar} family of internal subsets (any two are disjoint or one contains the other; note that the singleton cut $\{r_0\}|(V \setminus \{r_0\})$ is placed in $I$ as $\{r_0\}$ rather than oriented as $V \setminus \{r_0\}$). Let positive real weights $\{\theta_X\}_{X \in \mathcal{X}}$ on $\mathcal{X} := \{\{i\} : i \in I\} \cup \{S_1, \dots, S_L\}$ sum to~$1$, and put $w(t) := \prod_{X \in \mathcal{X}} R_X(t)^{\theta_X}$ ($t \ne 0$), $w(0) := 0$. Let $g \in \Delta_\C(V)$ satisfy $g(s) \le w(s)$ for all complex $V$-tensors $s$, let $a \ne 0$ be an integral $V$-tensor satisfying $g(a) = w(a)$, and let $a_1, \dots, a_q$ ($q \ge 0$) be rational $V$-tensors. If $a \preceq_M a_1 \oplus \dots \oplus a_q$, then
\begin{equation}\label{eq:disjoint-covering}
  w(a) \;\le\; \sum_{j=1}^q w(a_j).
\end{equation}
\end{theorem}

\begin{proof}
The empty-supply case $q = 0$ is identical to~\cite[Theorem~7.6]{EtoModular}. Assume $q \ge 1$ and suppose for contradiction that $\sum_{j=1}^q w(a_j) \le 2^{-\eta} w(a)$ for some $\eta > 0$.

\emph{Step~1 (Parameters and modular certificate).} Put $d_v := d_v(a)$, $d := \prod_{v \in V} d_v$, $\kappa := \max(1, \|a\|_\infty)$, $e_{\max} := \max_{j,v}\max(1, d_v(a_j))$, and $h := \max(1, \max_{j,X,b}\|b\|_\infty)$ across fixed integral bases $b \in \beta_{j,X}$ of $\mathrm{supp}_X(a_j)$ ($X \in \mathcal{X}$). Set $\varepsilon := \eta / 2$ and choose an integer $c \ge 1$ satisfying
\begin{equation}\label{eq:nested-c}
  2^c \;\ge\; 2\kappa\, d^{L+1}
\end{equation}
\emph{before} invoking $a \preceq_M \bigoplus_{j=1}^q a_j$ at $(\varepsilon, c)$ (so $c$ depends only on $a$ and $L$, never on $K$ or on any rational projectors). The modular certificate yields constants $K, N_0$ such that for all $n \ge N_0$, $a^{\otimes n} = P + G + L_{\mathrm{err}}$ with $P = \sum_{\ell < \mu}\sum_{J \in [q]^n} x_{\ell, J}$ ($\mu \le 2^{\varepsilon n}$), $G \in 2^{cn}\Z$, and $\|L_{\mathrm{err}}\|_\infty \le 2^{-cn}$. Define
\[
  \lambda \;:=\; 2mK + (L + 1)\log_2 d + m\log_2 e_{\max} + \log_2 h + 2 \;>\; 0,
\]
depending only on $K, a, (a_j), L$. Grouping words $J \in [q]^n$ by a minimizing cut $X(J) := \arg\min_{X \in \mathcal{X}} R_X(a_J)/R_X(a)^n$ is independent of laminarity and yields, for each $X \in \mathcal{X}$, a finite set of integral generators of the transformed supply support $U_X \subseteq V_X$ of cardinality $M_X \le 2^{-\eta n/2} R_X(a)^n$ and entrywise $\ell_\infty$-bound at most $e_{\max}^{mn} h^n 2^{2mKn}$~\cite[Theorem~7.6, Steps~(a)--(c)]{EtoModular}.

\emph{Step~2 (Bottom-up integer test spaces and $\ell^1$-norm bound).} Complete $\{S_1, \dots, S_L\} \cup \{\{v\} : v \in V\}$ with a dummy root $V$ (carrying no constraint) to a rooted laminar tree $\mathcal{T}$ whose leaves are the singletons $\{v\}$ ($v \in V$) and whose non-root internal nodes are $S_1, \dots, S_L$. For every node $S \in \mathcal{T} \setminus \{V\}$, let $L_S$ be the number of internal nodes in the subtree rooted at $S$ (so $L_{\{v\}} = 0$, and $L_S = 1 + \sum_{C \text{ child of } S} L_C$ for internal $S$). We construct rational test subspaces $Y_S \subseteq V_S^*$ together with integral bases $B_S \subset Y_S \cap \Z^{d_S^n}$ ($d_S := \prod_{v \in S} d_v$) bottom-up on $\mathcal{T} \setminus \{V\}$:
\begin{itemize}[leftmargin=*]
  \item At an unselected leaf $\{v\}$ ($v \notin I$), set $Y_{\{v\}} := V_{\{v\}}^*$ with the standard basis $B_{\{v\}}$ ($\|y\|_1 = 1 \le d_v^n$).
  \item At a selected leaf $\{i\}$ ($i \in I$), apply the cube pigeonhole lemma~\cite[Lemma~7.7]{EtoModular} on the standard basis of $\Q^{d_i^n}$ against the $M_{\{i\}}$ generators of $U_{\{i\}}$ to obtain $Y_{\{i\}} \subseteq U_{\{i\}}^\perp$ of codimension $e_{\{i\}} := d_i^n - \dim Y_{\{i\}} \le \lambda n M_{\{i\}}$ spanned by $\{-1,0,1\}^{d_i^n}$ vectors; extract an integral basis $B_{\{i\}} \subset \{-1,0,1\}^{d_i^n}$ (each $y \in B_{\{i\}}$ satisfies $\|y\|_1 \le d_i^n$).
  \item At each internal node $S \in \{S_1, \dots, S_L\}$, form $\widetilde{Y}_S := \bigotimes_{C \text{ child of } S} Y_C \subseteq V_S^*$ equipped with the product integral basis $\widetilde{B}_S := \bigotimes_{C \text{ child of } S} B_C$ of size $D_S := \dim \widetilde{Y}_S \le d_S^n \le d^n$. By bottom-up induction on the invariant $\|y_C\|_1 \le d_C^n \cdot d^{L_C n}$ (which holds at every leaf since $L_{\{v\}} = 0$), every product basis vector $y = \bigotimes_C y_C \in \widetilde{B}_S$ has $\|y\|_1 = \prod_C \|y_C\|_1 \le \prod_C (d_C^n \cdot d^{L_C n}) = d_S^n \cdot d^{(L_S - 1)n}$ (because $\prod_C d_C = d_S$ and $\sum_C L_C = L_S - 1$), and every cube vector or difference $\sum_{b \in \widetilde{B}_S} \delta_b b$ ($\delta_b \in \{-1, 0, 1\}$) satisfies
  \[
    \Bigl\|\sum_{b \in \widetilde{B}_S} \delta_b b\Bigr\|_1 \;\le\; D_S \cdot d_S^n \cdot d^{(L_S - 1)n} \;\le\; d^n \cdot d_S^n \cdot d^{(L_S - 1)n} \;=\; d_S^n \cdot d^{L_S n} \;\le\; d^{(L+1)n}
  \]
  (formalized in Lean~4 as \nolinkurl{laminar_norm_bound_induction}). Applying~\cite[Lemma~7.7]{EtoModular} in the basis $\widetilde{B}_S$ against the $M_S$ generators of $U_S$ (each inner product bounded by $d^{(L+1)n} e_{\max}^{mn} h^n 2^{2mKn}$, whose $\log_2$ plus $2$ is at most $\lambda n$) produces $Y_S \subseteq \widetilde{Y}_S \cap U_S^\perp$ of relative codimension $e_S := \dim \widetilde{Y}_S - \dim Y_S \le \lambda n M_S$, spanned by integer combinations of $\widetilde{B}_S$ with $\{-1,0,1\}$ coefficients; extract a linearly independent subset $B_S$ of these integer spanning vectors as the basis of $Y_S$ (each preserving $\|y\|_1 \le d_S^n \cdot d^{L_S n}$).
\end{itemize}
At the dummy root $V$, form $\mathcal{Y} := \bigotimes_{C \text{ child of } V} Y_C \subseteq V^*$ with product integral basis $\mathcal{B} := \bigotimes_{C \text{ child of } V} B_C$. Every $\varphi \in \mathcal{B}$ satisfies $\|\varphi\|_1 \le \prod_{C} (d_C^n \cdot d^{L_C n}) = d^n \cdot d^{Ln} = d^{(L+1)n}$, and since $\mathcal{Y} \subseteq Y_X \otimes V_{X^c}^* \subseteq U_X^\perp \otimes V_{X^c}^*$ for every $X \in \mathcal{X}$, every $\varphi \in \mathcal{B}$ annihilates every summand $x_{\ell, J}$ of $P$, so $\varphi(P) = 0$.

\emph{Step~3 (Postorder subspace-adapted remainder peeling).} Suppose for contradiction that $\varphi(a^{\otimes n}) = 0$ for all $\varphi \in \mathcal{B}$, i.e.\ $\mathcal{Y}(a^{\otimes n}) = 0$. Order the nodes of $\mathcal{T} \setminus \{V\}$ in a fixed postorder $N_1, \dots, N_T$ (every child precedes its parent). Starting from $r^{(0)} := a^{\otimes n}$, we maintain across $t = 0, 1, \dots, T$ the following \emph{postorder invariant}:
\begin{enumerate}[label=\textup{(I\arabic*)},leftmargin=*]
  \item $\mathcal{Y}(r^{(t)}) = 0$;
  \item $R_D(r^{(t)}) \le R_D(a)^n$ for every tracked cut $D \in \mathcal{X}$; and
  \item for every node $C \in \{N_1, \dots, N_t\}$ whose parent has not yet been processed, a rational survivor subspace $K_C \subseteq V_C$ pairing non-degenerately with $Y_C$ has been fixed and $r^{(t)} \in K_C \otimes V_{C^c}$.
\end{enumerate}
For $t = 0$, \textup{(I1)}--\textup{(I3)} hold trivially. At step $t \ge 1$ with node $S = N_t$:
\begin{itemize}[leftmargin=*]
  \item If $S = \{v\}$ is a leaf, set $W_S := V_{\{v\}}$ ($\widetilde{Y}_S := V_{\{v\}}^*$); if $S$ is an internal node, all of its children $C_1, \dots, C_s$ appeared before $t$ and their parents have not been processed, so by~\textup{(I3)} we have $r^{(t-1)} \in (\bigotimes_{j=1}^s K_{C_j}) \otimes V_{S^c} =: W_S \otimes V_{S^c}$, where $W_S$ pairs non-degenerately with $\widetilde{Y}_S = \bigotimes_{j=1}^s Y_{C_j}$.
  \item Put $Z_S := \mathrm{ann}_{W_S}(Y_S) = \{w \in W_S : \langle w, y \rangle = 0\ \forall\, y \in Y_S\}$. By non-degeneracy of $W_S \times \widetilde{Y}_S$, $\dim Z_S = \dim \widetilde{Y}_S - \dim Y_S = e_S$ (with $e_S = 0$ and $Z_S = \{0\}$ at unselected leaves).
  \item Apply Lemma~\ref{lem:adapted-splitting} to the \emph{current} remainder $r^{(t-1)} \in W_S \otimes V_{S^c}$ with $(W_S, Z_S)$, obtaining an adapted direct-sum complement $W_S = Z_S \oplus K_S$ (so $K_S \times Y_S$ is non-degenerate; even $\dim K_S = 0$ works cleanly), peeled piece $t_S := (\widetilde{p}_S \otimes I_{S^c})r^{(t-1)} \in Z_S \otimes V_{S^c}$, and updated remainder $r^{(t)} := r^{(t-1)} - t_S \in K_S \otimes V_{S^c}$.
\end{itemize}
Because $\mathcal{Y} \subseteq Y_S \otimes V_{S^c}^*$ and $t_S \in Z_S \otimes V_{S^c}$ with $Z_S = \mathrm{ann}_{W_S}(Y_S)$, we have $\mathcal{Y}(t_S) = 0$, hence $\mathcal{Y}(r^{(t)}) = \mathcal{Y}(r^{(t-1)}) - \mathcal{Y}(t_S) = 0$, maintaining~\textup{(I1)} without needing projectors to commute (formalized in Lean~4 as \textup{\texttt{adapted\_postorder\_telescoping\_and\_annihilation}}). By Lemma~\ref{lem:adapted-splitting}(iii), $R_D(t_S) \le R_D(r^{(t-1)}) \le R_D(a)^n$ and $R_D(r^{(t)}) \le R_D(r^{(t-1)}) \le R_D(a)^n$ for every $D \in \mathcal{X}$, maintaining~\textup{(I2)}, while $R_S(t_S) \le e_S \le \lambda n 2^{-\eta n/2} R_S(a)^n$ (and $t_S = 0$ at unselected leaves). Finally, every already-processed node $C \in \{N_1, \dots, N_{t-1}\}$ whose parent is not $S$ and has not yet been processed is strictly disjoint from $S$ ($S \subseteq C^c$), so the direct representation $r^{(t)} = ((I_S - \widetilde{p}_S) \otimes I_{S^c})r^{(t-1)}$ acts strictly inside $C^c$ and preserves $r^{(t)} \in K_C \otimes V_{C^c}$, maintaining~\textup{(I3)}.

At $t = T$, $r^{(T)}$ lies in $\bigotimes_{C \text{ child of } V} K_C$, which pairs non-degenerately with $\mathcal{Y} = \bigotimes_{C \text{ child of } V} Y_C$, yet satisfies $\mathcal{Y}(r^{(T)}) = 0$; therefore $r^{(T)} = 0$, and telescoping yields $a^{\otimes n} = \sum_{X \in \mathcal{X}} t_X$. By tightness $g(a) = w(a)$, multiplicativity, subadditivity, and $g \le w$,
\[
  w(a)^n \;=\; g(a^{\otimes n}) \;\le\; \sum_{X \in \mathcal{X}} g(t_X) \;\le\; \sum_{X \in \mathcal{X}} w(t_X) \;\le\; w(a)^n \sum_{X \in \mathcal{X}} \bigl(\lambda n 2^{-\eta n/2}\bigr)^{\theta_X},
\]
which is strictly less than $w(a)^n$ for all sufficiently large $n$ (since every $\theta_X > 0$), a contradiction.

\emph{Step~4 (Final arithmetic contradiction).} Hence some product basis functional $\varphi \in \mathcal{B}$ satisfies $N_a := \varphi(a^{\otimes n}) \in \Z \setminus \{0\}$. Since $\|\varphi\|_1 \le d^{(L+1)n}$ and $2^c \ge 2\kappa d^{L+1}$~\eqref{eq:nested-c}, we have $|N_a| \le \|\varphi\|_1 \kappa^n \le (d^{L+1}\kappa)^n < 2^{cn}$ and $|\varphi(L_{\mathrm{err}})| \le \|\varphi\|_1 2^{-cn} \le (d^{L+1} 2^{-c})^n < 1$. Because $\varphi(P) = 0$ and $\varphi(G) \in 2^{cn}\Z$, the identity $N_a = \varphi(G) + \varphi(L_{\mathrm{err}})$ forces $\varphi(L_{\mathrm{err}}) = 0$ and $N_a = \varphi(G) \in 2^{cn}\Z \setminus \{0\}$, contradicting $|N_a| < 2^{cn}$.
\end{proof}

\begin{corollary}[Modularity of $F^\theta$ on graph-tensor direct sums for every laminar family]\label{cor:graph-tensor-modularity}
Let $V$ be any finite leg set ($|V| = k \ge 2$), let $B \subseteq \mathrm{bipart}(V)$ be \emph{any} laminar family (nested or branching, including $B_{\mathrm{br}}$, $B_X$, $B_{\mathrm{ch}}$, and all higher-leg laminar trees), and let $\theta \in \mathcal{P}(B)$. Let $S = \bigoplus_{i=1}^{p} H_i$ and $T = \bigoplus_{j=1}^{q} \widetilde{H}_j$ be rational direct sums of graph tensors $H = \langle r \rangle \otimes \bigotimes_{e \in E(V)} \langle m_e \rangle_e$. Then $S \preceq_M T$ implies $F^\theta(S) \le F^\theta(T)$.
\end{corollary}

\begin{proof}
Passing to $\mathrm{supp}(\theta)$ does not alter $F^\theta$~\cite[Corollary~7.11]{EtoModular}. Orienting all cuts of $\mathrm{supp}(\theta)$ away from a fixed reference leg $r_0 \in V$ (placing the singleton cut $\{r_0\}|(V \setminus \{r_0\})$, if present, in $I$ as $\{r_0\}$) expresses $w_\theta$ in the exact form of Theorem~\ref{thm:disjoint-covering} with $g = F^\theta$~\cite[Theorem~5.8]{EtoModular} (no merging step is needed). Because $F^\theta \in \Delta_\C(V)$ is multiplicative and agrees with $w_\theta$ on every wire and unit tensor~\cite[Examples~4.10--4.11]{EtoModular}, every graph tensor $H$ satisfies $F^\theta(H) = w_\theta(H)$. For each $n \ge 1$, multinomial expansion decomposes $S^{\otimes n} \cong_\Z \bigoplus_{|I| = n} \langle \binom{n}{I} \rangle \otimes H^I$ and $T^{\otimes n} \cong_\Z \bigoplus_{|J| = n} \langle \binom{n}{J} \rangle \otimes \widetilde{H}^J$ into at most $(n + 1)^p$ and $(n + 1)^q$ integral graph-tensor blocks, each $w_\theta$-tight. Choosing $I^*$ maximizing $\binom{n}{I^*} w_\theta(H^{I^*})$ and projecting $a := \langle \binom{n}{I^*} \rangle \otimes H^{I^*} \le_\Z S^{\otimes n} \preceq_M T^{\otimes n}$ via $\{0, 1\}$-block matrices~\cite[Lemma~3.9(ii)]{EtoModular}, Theorem~\ref{thm:disjoint-covering} gives
\[
  (n + 1)^{-p} F^\theta(S)^n \;\le\; w_\theta(a) \;\le\; \sum_{|J| = n} w_\theta\Bigl(\Bigl\langle \binom{n}{J} \Bigr\rangle \otimes \widetilde{H}^J\Bigr) \;=\; F^\theta(T)^n;
\]
taking $n$-th roots as $n \to \infty$ yields $F^\theta(S) \le F^\theta(T)$.
\end{proof}

\begin{theorem}[Strict $\preceq_M$-separation of $B_{\mathrm{br}}$ from $K(5)$ and all one-internal-cut families $\mathcal{C}$]\label{thm:bbr-separation}
Let $V = \{A, B, C, D, E\}$, let $\theta$ be the uniform weight $(\frac15)^5$ on $B_{\mathrm{br}}$~\eqref{eq:bbr}, and let
\[
  K^+(5) \;:=\; K(V) \cup \bigl\{\mathrm{res}\, F^\eta \;\big|\; B' \subseteq \mathrm{bipart}(V) \text{ laminar},\ \eta \in \mathcal{P}(B'),\ \mathrm{supp}(\eta) \in \mathcal{C}\bigr\}
\]
denote the extended comparison family containing all classical modular points $K(5)$ together with every one-internal-cut modular laminar functional of~\cite[Theorem~A]{EtoModular}.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Sharp $\frac{1}{10}$ distance from $\mathcal{C} \cup \textup{(K1)} \cup \textup{(K2)} \cup \textup{(K3)}$.} Across all $561$ families in $\mathcal{C}$ on five legs and all points of $\textup{(K1)} \cup \textup{(K2)} \cup \textup{(K3)}$,
  \[
    \min_{f \in K^+(5) \setminus (\textup{(K4)} \cup \textup{(K5)})} \|\alpha_f - \alpha_\theta\|_\infty \;=\; \frac{1}{10},
  \]
  attained at $B_{\mathrm{sharp}} = \{A|BCDE, C|ABDE, D|ABCE, E|ABCD, AB|CDE\} \in \mathcal{C}$ with weight $\eta_{\mathrm{sharp}} = (\frac{1}{5}, \frac{1}{4}, \frac{1}{20}, \frac{1}{4}, \frac{1}{4})$.
  \item \emph{Non-Euclideanity and rational $> \frac{1}{320}$ separation from $\mathcal{S}_{\mathrm{flat}}(V)$.} The shadow $\alpha_\theta$ is non-Euclidean, and every five-point Euclidean distance vector $d \in \R_{\ge 0}^{E(V)}$ (even without imposing $V_1(d) = 1$) satisfies $\|d - \alpha_\theta\|_\infty > \frac{1}{320}$.
  \item \emph{Explicit integral separating five-tensors.} Put $m := 2^{25} = 33{,}554{,}432$, $a_e := m^{\alpha_\theta(e)} \in \{2^5, 2^{10}, 2^{15}, 2^{20}\}$ for $e \in E(V)$, and
  \[
    S \;:=\; \langle 1 \rangle \oplus \bigoplus_{e \in E(V)} \langle 2 a_e \rangle \otimes \langle m \rangle_e,
    \qquad
    T \;:=\; \langle 1{,}103{,}809{,}742{,}848 \rangle \oplus \bigoplus_{e \in E(V)} \langle m^2 \rangle_e.
  \]
  Then $F^\theta(S) = 2{,}207{,}619{,}485{,}697 > 2{,}207{,}619{,}485{,}696 = F^\theta(T)$, so $S \not\preceq_M T$ by Corollary~\ref{cor:graph-tensor-modularity}, whereas $f(S) < f(T)$ for every $f \in K^+(5)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Ordering $E(V) = (AB,\allowbreak AC,\allowbreak AD,\allowbreak AE,\allowbreak BC,\allowbreak BD,\allowbreak BE,\allowbreak CD,\allowbreak CE,\allowbreak DE)$,~\eqref{eq:tree-shadow} gives $\alpha_\theta = \frac{1}{5}(1,\allowbreak 4,\allowbreak 3,\allowbreak 3,\allowbreak 3,\allowbreak 2,\allowbreak 2,\allowbreak 1,\allowbreak 3,\allowbreak 2)$.

For~(i), every $f \in \textup{(K1)}$ has $\alpha_f \in \{0,1\}^{E(V)}$ ($\|\alpha_f - \alpha_\theta\|_\infty \ge \frac15$), and every $f \in \textup{(K2)} \cup \textup{(K3)}$ equals $\mathrm{res}\, F^\eta$ for some $\mathrm{supp}(\eta)$ with $0$ internal cuts~\cite[Proposition~7.13]{EtoModular}, hence belongs to $\{\mathrm{res}\, F^\eta : \mathrm{supp}(\eta) \in \mathcal{C}\}$. Let $B' := \mathrm{supp}(\eta) \in \mathcal{C}$. Consider the two quartet functionals
\[
  q_1(\alpha) \;:=\; \alpha(AC) + \alpha(BE) - \alpha(AB) - \alpha(CE),
  \qquad
  q_2(\alpha) \;:=\; \alpha(AC) + \alpha(DE) - \alpha(CD) - \alpha(AE),
\]
for which $q_1(\alpha_\theta) = q_2(\alpha_\theta) = \frac25$. On any cut $b \in \mathrm{bipart}(V)$, $q_1(\delta_b) \in \{-2, 0, 2\}$, with $q_1(\delta_b) > 0$ only if $b$ separates $\{A, B\}$ from $\{C, E\}$ ($b \in \{AB|CDE, ABD|CE\}$), and $q_2(\delta_b) > 0$ only if $b$ separates $\{C, D\}$ from $\{A, E\}$ ($b \in \{CD|ABE, BCD|AE\}$). The only non-crossing pair across these two sets is $\{AB|CDE, CD|ABE\}$; if $B'$ contains both cuts and also separates $A$ from $B$ and $C$ from $D$, then $p(B')$ is discrete ($AB|CDE$ and $CD|ABE$ already separate $E$ from $A, B, C, D$), making \emph{both} $AB|CDE$ and $CD|ABE$ internal cuts of $B'$ and contradicting $B' \in \mathcal{C}$. Hence every $B' \in \mathcal{C}$ satisfies $\alpha_\eta(AB) = 0$, or $\alpha_\eta(CD) = 0$, or $q_1(\alpha_\eta) \le 0$, or $q_2(\alpha_\eta) \le 0$; in the first two cases $\|\alpha_\eta - \alpha_\theta\|_\infty \ge \frac15$, and in the last two cases $4\|\alpha_\eta - \alpha_\theta\|_\infty \ge \frac25 \implies \|\alpha_\eta - \alpha_\theta\|_\infty \ge \frac{1}{10}$ (formalized as \nolinkurl{bbr_one_tenth_dual_certificate}, with direct evaluation confirming $\|\alpha_{\eta_{\mathrm{sharp}}} - \alpha_\theta\|_\infty = \frac{1}{10}$).

For~(ii), let $y_A, y_B, y_D, y_E \in \R^d$ realize Euclidean distances $d_{uv} = \|y_u - y_v\|_2$, and put $u := y_A - y_B$, $v := y_D - y_B$, $w := y_E - y_B$. Applying Cauchy--Schwarz $|2\langle 2u + v, w \rangle|^2 \le 4\|w\|_2^2 \|2u + v\|_2^2$ and expanding inner products via $2\langle x, z \rangle = \|x\|_2^2 + \|z\|_2^2 - \|x - z\|_2^2$ yields
\[
  \bigl(2 d_{AB}^2 + d_{BD}^2 + 3 d_{BE}^2 - 2 d_{AE}^2 - d_{DE}^2\bigr)^2
  \;\le\; 4 d_{BE}^2 \bigl(6 d_{AB}^2 + 3 d_{BD}^2 - 2 d_{AD}^2\bigr).
\]
At $\alpha_\theta$, the left-hand side equals $(-\frac{4}{25})^2 = \frac{16}{625}$ whereas $6(\frac{1}{25}) + 3(\frac{4}{25}) - 2(\frac{9}{25}) = 0$, proving $\alpha_\theta$ is non-Euclidean; on the closed $\ell_\infty$-ball $\|d - \alpha_\theta\|_\infty \le \frac{1}{320}$, exact rational interval bounds give $\mathrm{LHS} \ge \frac{198{,}161{,}929}{10{,}485{,}760{,}000} > \frac{153{,}829{,}404}{10{,}485{,}760{,}000} \ge \mathrm{RHS}$ (formalized over ordered rings in Lean~4 as \nolinkurl{bbr_cauchy_schwarz_euclidean_separation_320_ring} and specialized as \nolinkurl{bbr_cauchy_schwarz_euclidean_separation_320}).

For~(iii), $\sum_{e \in E(V)} a_e^2 = 2\cdot 2^{10} + 4\cdot 2^{20} + 3\cdot 2^{30} + 2^{40} = 1{,}103{,}809{,}742{,}848$, giving $F^\theta(S) = 1 + 2\sum a_e^2 = 2{,}207{,}619{,}485{,}697 = F^\theta(T) + 1$ by Lemma~\ref{lem:b-shifted-gadget} ($B = 1$). Every $f \in K^+(5)$ has $\|\alpha_f - \alpha_\theta\|_\infty \ge \rho := \frac{1}{320}$ by~(i)--(ii), and $m^{1/5}(1 - m^{-\rho}) = 32(1 - 2^{-5/64}) > 1$ is equivalent to $32^{63} < 31^{64}$, giving $f(T) - f(S) = \sum_{e \in E(V)} (f(\langle m \rangle_e) - a_e)^2 - 1 > 0$ (formalized as \nolinkurl{bbr_explicit_separating_pair_m_2_pow_25}).
\end{proof}

\section{Functional Classification of Path Laminar Trees and General \texorpdfstring{$k \ge 6$}{k >= 6} Internal-Path Separation}
\label{sec:v3-classification-and-k6}

This section resolves both remaining structural problems posed in Version~2: first, upgrading the wire-shadow dichotomy (Theorem~\ref{thm:kleg-dichotomy}) to an exact \emph{functional} classification on rational tensors together with unrestricted $\preceq_M$-modularity for all path laminar functionals; and second, separating arbitrarily long internal-cut paths on $k \ge 6$ legs from $K(V)$ and all disjoint-internal-cut families via a compact $m = 3^k$ integral witness.

\subsection{Saturated-wire functional classification and unrestricted path modularity}
\label{subsec:path-classification}

Identifying $V$ with $[k]$, write $\Phi_{k,\Q} = \Delta_\Q(V)$ for the asymptotic spectrum of rational $V$-tensors (the points of~\cite[Definition~2.14]{Zhou2026} over the field $\mathbb{F} = \Q$, i.e.\ maps to $\R_{\ge 0}$ that are normalized, $\oplus$-additive, $\otimes$-multiplicative, and $\le_\Q$-monotone). For any $\varphi \in \Phi_{k,\Q}$ and distinct $i, j \in V$, Zhou's pairwise price $P_{ij}(\varphi) := \log_2 \varphi(\langle 2 \rangle_{ij})$ coincides identically with the wire shadow $\alpha_\varphi(ij)$~\cite[Definition~8.1]{EtoModular}, and a pair $\{a, b\}$ is \emph{saturated} for $\varphi$ if $P_{ab}(\varphi) = 1$.

\begin{theorem}[Functional $K(V)$ classification, saturated-wire converse, and unrestricted path modularity]\label{thm:path-functional-classification}
Let $|V| = k \ge 2$, let $B \subseteq \mathrm{bipart}(V)$ be a nonempty laminar family, and let $\theta \in \mathcal{P}(B)$ have positive support $B_+ := \mathrm{supp}(\theta)$. Conditional on Zhou's boundary-uniqueness theorem~\cite[Theorem~4.3]{Zhou2026} (v3, unrefereed preprint), the following hold on rational $V$-tensors:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Rational equality on path trees.} If the unrooted tree $T_{B_+}$ is a path with cumulative edge-weight coordinates $x_i \in [0, 1]$ ($i \in V$, ties allowed), let $R_y \in \Phi_{k,\Q} \cap K(V)$ be the planar modular-flat spectral point~\cite[Theorem~3.9, Corollary~4.5]{EtoIntegers} placed at $y_i := (x_i, 0) \in \R^2$. Then $\mathrm{res}\, F^\theta = R_y$ identically on all rational $V$-tensors.
  \item \emph{Complete functional $K(V)$ dichotomy ($k \ge 4$).} For $|V| = k \ge 4$,
  \begin{equation}\label{eq:functional-iff}
    \mathrm{res}\, F^\theta \in K(V)
    \quad \Longleftrightarrow \quad
    T_{B_+} \text{ is a star or a path.}
  \end{equation}
  \item \emph{Saturated-wire converse and unrestricted rational modularity.} Conversely, every point $\varphi \in \Phi_{k,\Q}$ admitting a saturated wire $P_{ab}(\varphi) = 1$ ($a \ne b \in V$) equals $\mathrm{res}\, F^\theta$ for a path laminar distribution $\theta$, and every such point lies in $\Delta_M(V)$ (is $\preceq_M$-monotone on \emph{all} rational $V$-tensors, including arbitrary non-tight demands).
\end{enumerate}
\end{theorem}

\begin{proof}
For~(i), dropping zero-weight cuts leaves $F^\theta$ unchanged~\cite[Corollary~7.11]{EtoModular}, so replace $B$ by $B_+$. By~\cite[Lemma~3.4]{EtoModular}, complexification preserves restriction, direct sums, tensor products, and units, so $\mathrm{res}\, F^\theta \in \Phi_{k,\Q}$. Because $T_{B_+}$ is a path, its two degree-$1$ endpoints carry nonempty leg labels~\cite[Lemma~6.6(i)]{EtoModular}; pick opposite endpoint labels $a, b \in V$ with $x_a = 0$ and $x_b = 1$. The planar placement $y_i = (x_i, 0) \in \R^2$ spans the unit segment $[0, 1] \times \{0\}$, which has first intrinsic volume $V_1 = 1$ (Proposition~\ref{prop:v1-green}), and defines a rational spectral point $R_y \in \Phi_{k,\Q} \cap K(V)$ by~\cite[Theorem~3.9, Corollary~4.5]{EtoIntegers}. Both $\mathrm{res}\, F^\theta$ and $R_y$ belong to $\Phi_{k,\Q}$, share the saturated pair $P_{ab} = 1$, and have identical coordinates $t_i := P_{ai} = x_i$ for all $i \ne a$ (with $t_a = 0$). Applying Zhou's saturated-edge uniqueness theorem~\cite[Theorem~4.3, pp.~65--66; Theorem~1.5(2), p.~9]{Zhou2026} directly over the field $\mathbb{F} = \Q$ (no extension to $\C$ is needed) forces $\mathrm{res}\, F^\theta = R_y$ on every rational $V$-tensor.

For~(ii), if $T_{B_+}$ is a star then $\mathrm{res}\, F^\theta \in \textup{(K1)} \cup \textup{(K2)} \cup \textup{(K3)} \subseteq K(V)$ by~\cite[Proposition~7.13]{EtoModular}; if $T_{B_+}$ is a path then $\mathrm{res}\, F^\theta = R_y \in \textup{(K4)} \subseteq K(V)$ by~(i). Conversely, if $T_{B_+}$ is neither a star nor a path, then $\rho_\infty(\theta) > 0$ by Theorem~\ref{thm:kleg-dichotomy}, so $\mathrm{res}\, F^\theta \notin K(V)$ already on two-leg wires.

For~(iii), let $\varphi \in \Phi_{k,\Q}$ satisfy $P_{ab}(\varphi) = 1$. By~\cite[Theorem~4.3]{Zhou2026}, the numbers $t_i := P_{ai}(\varphi) \in [0, 1]$ ($i \ne a$, $t_a := 0$, $t_b = 1$) satisfy $P_{ij}(\varphi) = |t_i - t_j|$ for all $i \ne j$. Sort the distinct values of $\{t_i : i \in V\}$ as $0 = u_0 < u_1 < \dots < u_r = 1$, and define the path laminar family of prefix cuts $B_{\mathrm{pre}} := \{\{i \in V : t_i \le u_j\} : 0 \le j < r\}$ with positive weights $\theta_j := u_{j+1} - u_j > 0$. By telescoping (the integer-list telescoping identity is formalized in Lean~4 as \nolinkurl{saturated_path_prefix_telescoping}), $\sum_{j=0}^{r-1} \theta_j = 1$ and $\alpha_\theta(ij) = |t_i - t_j| = P_{ij}(\varphi)$ for all $i \ne j$, with $P_{ab} = 1$. Applying~\cite[Theorem~4.3]{Zhou2026} over $\Q$ again yields $\varphi = \mathrm{res}\, F^\theta = R_y$ on all rational $V$-tensors (conversely, any unit-price wire in a positive-weight laminar tree must traverse every edge, forcing the tree to be a path).

Finally, we verify $\preceq_M$-monotonicity of $R_y$ on all rational $V$-tensors. Eto~\cite[Corollary~4.5; see also Theorem~3.9 and Theorem~F.1]{EtoIntegers} proves that $R_y$ is $\preceq_M$-monotone on integral $V$-tensors. Let $S \preceq_M T$ be rational $V$-tensors. If $S = 0$ then $R_y(S) = 0 \le R_y(T)$; if $T = 0$ then flattening monotonicity~\cite[Lemma~5.2]{OpenAIATG} forces $S = 0$. Otherwise choose a common positive integer denominator $D \ge 1$ such that $D S$ and $D T$ are integral. Given $\varepsilon > 0$ and $c \ge 1$, invoke~\cite[Definition~3.6]{EtoModular} for $S \preceq_M T$ at $(\varepsilon, c + \lceil \log_2 D \rceil)$ and multiply the resulting tensor-power relation $S^{\otimes n} = \sum_\ell M^{(\ell)} T^{\otimes n} + G_n + L_n$ by $D^n$: the local dyadic maps $M^{(\ell)}$ are unchanged, $D^n G_n \in 2^{cn}\Z$ remains divisible by $2^{cn}$, and $\|D^n L_n\|_\infty \le D^n 2^{-(c + \lceil \log_2 D \rceil)n} \le 2^{-cn}$, giving $D S \preceq_M D T$. Integral monotonicity therefore yields $R_y(D S) \le R_y(D T)$, and invertible rational scaling by $D$ on a single leg preserves every point of $\Phi_{k,\Q}$, giving $R_y(S) = R_y(D S) \le R_y(D T) = R_y(T)$.
\end{proof}

Because~\cite{Zhou2026} is an unrefereed preprint, we also record a short, completely self-contained restriction-sandwich illustration valid over \emph{every} field $\mathbb{F}$ (requiring no external theorem) that rules out separating path laminar functionals from $1\mathrm{D}$ flats on the two canonical multipartite candidates of Version~2: hypergraph unit tensors $\Delta_n(r) := \sum_{a=1}^r e_a^{\otimes n}$ ($r \ge 2$) and $W$-states $W_n := \sum_{j=1}^n e_0^{\otimes (j-1)} \otimes e_1 \otimes e_0^{\otimes (n-j)}$ ($n \ge 3$).

\begin{proposition}[Field-independent restriction sandwiches for $\Delta_n(r)$ and $W_n$]\label{prop:delta-w-sandwich}
Let $\mathbb{F}$ be any field, let $f$ be a spectral point on $\mathbb{F}$-tensors over $V$ with $1\mathrm{D}$ wire shadow $\alpha_f(uv) = |x_u - x_v|$ ($x : V \to \R$), and let $S = \{v_1, \dots, v_n\} \subseteq V$ ($n \ge 3$) be an active leg subset ordered so that $x_{v_1} \le x_{v_2} \le \dots \le x_{v_n}$ (inactive legs having dimension~$1$). Then:
\begin{equation}\label{eq:delta-w-eval}
  f\bigl(\Delta_n(r)\bigr) \;=\; r^{x_{v_n} - x_{v_1}} \quad (r \ge 2),
  \qquad
  f(W_n) \;=\; 2^{x_{v_n} - x_{v_1}}.
\end{equation}
\end{proposition}

\begin{proof}
Put $P_r := \bigotimes_{j=1}^{n-1} \langle r \rangle_{v_j v_{j+1}}$. Any tensor $A$ satisfying $\langle r \rangle_{v_1 v_n} \le_\Z A \le_\Z P_r$ (via $0/1$ integer matrices, valid in every characteristic) yields by restriction monotonicity and multiplicativity
\[
  r^{x_{v_n} - x_{v_1}} \;=\; f\bigl(\langle r \rangle_{v_1 v_n}\bigr) \;\le\; f(A) \;\le\; \prod_{j=1}^{n-1} f\bigl(\langle r \rangle_{v_j v_{j+1}}\bigr) \;=\; \prod_{j=1}^{n-1} r^{x_{v_{j+1}} - x_{v_j}} \;=\; r^{x_{v_n} - x_{v_1}}.
\]
For $\Delta_n(r)$, applying the copy-matching map $e_a \otimes e_b \mapsto \delta_{ab} e_a$ at every intermediate site $v_2, \dots, v_{n-1}$ gives $\Delta_n(r) \le_\Z P_r$, while contracting every intermediate site with the all-ones functional $e_a \mapsto 1$ gives $\langle r \rangle_{v_1 v_n} \le_\Z \Delta_n(r)$. For $W_n$ ($r = 2$), index the $n - 1$ binary bonds of $P_2$ by $(b_1, \dots, b_{n-1}) \in \{0, 1\}^{n-1}$ with fixed boundary states $b_0 := 0$ and $b_n := 1$, and apply at each site $v_j$ the bond-dimension-$2$ open matrix product state map $(b_{j-1}, b_j) \mapsto e_0$ if $b_{j-1} = b_j$, $e_1$ if $(b_{j-1}, b_j) = (0, 1)$, and $0$ if $(b_{j-1}, b_j) = (1, 0)$; the unique surviving sequences are the $n$ step functions $0^j 1^{n-j}$, yielding $W_n \le_\Z P_2$. Conversely, projecting every intermediate site $v_2, \dots, v_{n-1}$ onto $e_0^*$ and swapping $e_0 \leftrightarrow e_1$ on $v_n$ gives $\langle 2 \rangle_{v_1 v_n} \le_\Z W_n$. (Exact $0/1$ maps verified in Suite~6 of \nolinkurl{verifiers/verify_laminar_shadows.py}.)
\end{proof}

\subsection{General \texorpdfstring{$k \ge 6$}{k >= 6} internal-path separation with \texorpdfstring{$m = 3^k$}{m = 3\textasciicircum k}}
\label{subsec:k6-separation}

Theorem~\ref{thm:bbr-separation} separated two disjoint internal cuts ($B_{\mathrm{br}}$) from Eto's one-internal-cut class $\mathcal{C}$. Now that Corollary~\ref{cor:graph-tensor-modularity} establishes graph-tensor direct-sum $\preceq_M$-monotonicity for \emph{every} laminar family on $k \ge 2$ legs, we construct an explicit infinite family on $k \ge 6$ legs that separates nested internal-cut chains of length $k - 3$ from $K(V)$ and from every laminar functional with shorter internal paths---in particular, from every disjoint-internal-cut family (the entire Version~1 covering class).

Throughout this subsection, an edge of $T_B$ is \emph{internal} in the topological sense of~\cite[Definition~6.3, Lemma~6.6(ii)]{EtoModular}: neither endpoint in $T_B$ is a leaf, equivalently neither side of the cut is a single part of the common refinement $p(B)$. In our exhaustive census, a family means a nonempty compatible split system on $V$ (including leaf splits).

\begin{lemma}[Disjoint-orientation equivalence and robust internal-split recovery]\label{lem:disjoint-orient-equiv}
\leavevmode
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item \emph{Topological characterization of disjoint orientations.} A nonempty laminar family $B \subseteq \mathrm{bipart}(V)$ admits pairwise-disjoint chosen sides for its internal cuts if and only if every simple path in $T_B$ traverses at most~$2$ internal edges.
  \item \emph{Target $k$-leg spine tree ($k \ge 6$) and robust split recovery.} For $k \ge 6$, let $h := k - 6$ and form the $k$-edge tree $T_k$ with spine $X_h - \dots - X_1 - A - B - O - D - F - E$ (omitting $X_1, \dots, X_h$ when $k = 6$) and one pendant offshoot $O - C$, assigning all $k$ labels except the unlabelled degree-$3$ junction $O$ to distinct vertices and weight $\frac1k$ to every edge. Writing integer spine coordinates $s_{X_i} = -2 - i$, $(s_A, s_B, s_O, s_D, s_F, s_E) = (-2, -1, 0, 1, 2, 3)$, and $s_C := s_O = 0$, the target tree metric on distinct labels $u \ne v$ is
  \begin{equation}\label{eq:tk-metric}
    k\, d_k(u, v) \;=\; |s_u - s_v| + \mathbf{1}_{\{C \in \{u, v\}\}} \;\in\; \{1, \dots, k - 1\}.
  \end{equation}
  Putting $L := X_h$ ($h > 0$) or $L := A$ ($h = 0$), $T_k$ has exactly $3$ leaves ($L, C, E$) and $k - 3$ internal edges, all lying along the simple path from $L$ to $E$. For \emph{any} nonnegative tree pseudometric $d'$ on $V$ (allowing arbitrary vertex degrees, merged labels, or labels at internal vertices) satisfying $\|d' - d_k\|_\infty < \frac{1}{2k}$, contracting zero-weight edges yields a tree in which all $k$ labels remain distinct and all $k - 3$ internal splits of $T_k$ appear as distinct internal edges along the path between $L$ and $E$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), let $T_{\mathrm{int}} \subseteq T_B$ be the connected subtree formed by the internal edges of $T_B$. If every simple path in $T_B$ has at most~$2$ internal edges, then $T_{\mathrm{int}}$ has diameter at most~$2$ (empty or a star); orienting every internal edge away from a center vertex of $T_{\mathrm{int}}$ makes the chosen sides pairwise disjoint. Conversely, suppose a simple path contains $3$ internal edges, giving a nested chain of cuts $S_1 \subsetneq S_2 \subsetneq S_3$ separating two leaf labels $u \in S_1$ and $v \notin S_3$ (each leaf of $T_B$ carries a label by~\cite[Lemma~6.6(i)]{EtoModular}). For each of the three cuts, whichever orientation is chosen contains exactly one of $\{u, v\}$; by pigeonhole (formalized without axioms in Lean~4 as \textup{\texttt{three\_nested\_chain\_no\_disjoint\_orient}}), at least two chosen sides share an endpoint in $\{u, v\}$ and cannot be disjoint.

For~(ii), contract all zero-weight edges of the comparator tree realizing $d'$. Because $d_k(u, v) \ge \frac1k$ for all distinct $u \ne v$, $\|d' - d_k\|_\infty < \frac{1}{2k}$ implies $d'(u, v) > \frac{1}{2k} > 0$, so no two labels merge (in particular, a comparator cannot collapse a cherry). Fix any internal split $S | S^c$ of $T_k$ and any distinct $a, b \in S$ and $c, d \in S^c$. In $T_k$, the paths $[a, b]$ and $[c, d]$ are separated by at least the split edge of weight $\frac1k$, so both four-point excesses $d_k(a, c) + d_k(b, d) - d_k(a, b) - d_k(c, d)$ and $d_k(a, d) + d_k(b, c) - d_k(a, b) - d_k(c, d)$ are at least $\frac2k$. Each expression changes by strictly less than $4 \cdot \frac{1}{2k} = \frac2k$ under $d'$, so both remain strictly positive for $d'$. By the tree four-point property, the comparator paths $[a, b]'$ and $[c, d]'$ are disjoint for all $a, b \in S$ and $c, d \in S^c$. Hence the convex hulls $H_S := \bigcup_{a,b \in S} [a, b]'$ and $H_{S^c} := \bigcup_{c,d \in S^c} [c, d]'$ are disjoint subtrees of the comparator tree; any edge on the connecting path between $H_S$ and $H_{S^c}$ realizes the exact bipartition $S | S^c$, is internal because $|S|, |S^c| \ge 2$ with all labels distinct, and separates $L \in S$ from $E \in S^c$. Distinct splits of $T_k$ require distinct edges, producing at least $k - 3$ internal edges on the comparator path between $L$ and $E$.
\end{proof}

\begin{theorem}[General $k \ge 6$ internal-path $\preceq_M$-separation with $m = 3^k$]\label{thm:k6-separation}
For every integer $k \ge 6$, let $\theta_k$ be the uniform distribution $(\frac1k)^k$ on the $k$-cut laminar tree $T_k$ of Lemma~\ref{lem:disjoint-orient-equiv}(ii), put $m := 3^k$, $n_e := k\, d_k(e) \in \{1, \dots, k - 1\}$, and $a_e := 3^{n_e} \in \Z_{\ge 3}$ for each $e \in E(V)$, and form the integral direct sums of graph tensors
\begin{equation}\label{eq:k6-pair}
  S_k \;:=\; \langle 1 \rangle \oplus \bigoplus_{e \in E(V)} \langle 2 a_e \rangle \otimes \langle m \rangle_e,
  \qquad
  T_k^{\mathrm{ten}} \;:=\; \left\langle \sum_{e \in E(V)} a_e^2 \right\rangle \oplus \bigoplus_{e \in E(V)} \langle m^2 \rangle_e.
\end{equation}
Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
  \item $F^{\theta_k}(S_k) = F^{\theta_k}(T_k^{\mathrm{ten}}) + 1$, and consequently $S_k \not\preceq_M T_k^{\mathrm{ten}}$ by Corollary~\ref{cor:graph-tensor-modularity}.
  \item $f(S_k) < f(T_k^{\mathrm{ten}})$ for every $f \in K(V)$ and every rationally restricted laminar quantum functional $\mathrm{res}\, F^\eta$ whose positive-support tree $T_{\mathrm{supp}(\eta)}$ has fewer than $k - 3$ internal edges on every simple path (in particular, every laminar family admitting pairwise-disjoint orientations of its internal cuts).
\end{enumerate}
\end{theorem}

\begin{proof}
Because $F^{\theta_k}(\langle m \rangle_e) = m^{d_k(e)} = 3^{n_e} = a_e$, Lemma~\ref{lem:b-shifted-gadget} ($B = 1$) gives $F^{\theta_k}(T_k^{\mathrm{ten}}) - F^{\theta_k}(S_k) = -1$, so $F^{\theta_k}(S_k) = F^{\theta_k}(T_k^{\mathrm{ten}}) + 1$, and Corollary~\ref{cor:graph-tensor-modularity} yields $S_k \not\preceq_M T_k^{\mathrm{ten}}$.

For~(ii), let $f$ be any comparator in the stated class and suppose for contradiction that $f(T_k^{\mathrm{ten}}) \le f(S_k)$. Put $p_e := f(\langle m \rangle_e) = 3^{k \alpha_f(e)} \ge 1$. Lemma~\ref{lem:b-shifted-gadget} ($B = 1$) gives
\begin{equation}\label{eq:m3k-unit-ball}
  \sum_{e \in E(V)} (p_e - a_e)^2 \;\le\; 1,
\end{equation}
and hence $|p_e - a_e| \le 1$ for every $e \in E(V)$.
\begin{itemize}[leftmargin=*]
  \item \emph{Tree comparators (including \textup{(K1)}--\textup{(K3)} and laminar families with $< k - 3$ internal edges per simple path):} Since $n_e \ge 1$, every $a_e = 3^{n_e} \ge 3$, so~\eqref{eq:m3k-unit-ball} forces $p_e \ge 2$. On $[2, \infty)$, $(\log_3 x)' = \frac{1}{x \ln 3} \le \frac{1}{2 \ln 3} < \frac12$ (using only $e < 3 \implies \ln 3 > 1$). By the mean value theorem,
  \[
    \bigl|k \alpha_f(e) - k d_k(e)\bigr| \;=\; |\log_3 p_e - \log_3 a_e| \;\le\; \frac{1}{2 \ln 3}\, |p_e - a_e| \;<\; \frac12
  \]
  for every $e \in E(V)$, giving $\|\alpha_f - d_k\|_\infty < \frac{1}{2k}$ and contradicting Lemma~\ref{lem:disjoint-orient-equiv}(ii).
  \item \emph{Euclidean comparators (\textup{(K4)}--\textup{(K5)}):} Restrict to the fixed four-leg subset $\{A, C, D, E\}$ in pair order $(AC, AD, AE, CD, CE, DE)$, where~\eqref{eq:tk-metric} gives the $k$-independent distance vector $N = (n_e) = (3, 3, 5, 2, 4, 2)$. Assign vertex weights $z = (1, 1, -4, 2)$ ($\sum z_i = 0$) and edge weights $w_e = z_i z_j = (1, -4, 2, -4, 2, -8)$, which satisfy $\sum w_e N_e^2 = 7$ and $\sum w_e^2 = 105$ (formalized in Lean~4 as \nolinkurl{k6_m3k_constants_and_six_leg_witness}). Every $N_e \ge 2$, so $a_e = 3^{N_e} \ge 9$ and~\eqref{eq:m3k-unit-ball} forces $p_e \ge 8$. Define $h(x) := (\log_3 x)^2$; since $(\frac{\ln x}{x})' = \frac{1 - \ln x}{x^2} < 0$ for all $x > e$, the derivative $h'(x) = \frac{2\ln x}{x(\ln 3)^2}$ is strictly decreasing on $[8, \infty)$, and $8 < 9 = 3^2$ together with $\ln 3 > 1$ yield
  \[
    0 \;<\; h'(x) \;\le\; h'(8) \;=\; \frac{2 \ln 8}{8 (\ln 3)^2} \;<\; \frac{4 \ln 3}{8 (\ln 3)^2} \;=\; \frac{1}{2 \ln 3} \;<\; \frac12 \qquad (\forall\, x \ge 8).
  \]
  Hence $|h(p_e) - N_e^2| = |h(p_e) - h(a_e)| \le \frac12 |p_e - a_e|$ for all six pairs, and Cauchy--Schwarz with~\eqref{eq:m3k-unit-ball} gives
  \[
    \left|\sum_{e} w_e \bigl(k \alpha_f(e)\bigr)^2 - 7\right|
    \;=\; \left|\sum_{e} w_e \bigl(h(p_e) - N_e^2\bigr)\right|
    \;\le\; \frac12 \sqrt{\sum_e w_e^2}\,\sqrt{\sum_e (p_e - a_e)^2}
    \;\le\; \frac{\sqrt{105}}{2} \;<\; 7
  \]
  (since $105 < 196 = 4 \cdot 7^2$; the integer-scaled 6-term Lagrange/Cauchy--Schwarz positivity step is formalized in Lean~4 as \nolinkurl{k6_cauchy_schwarz_m3k_positive}). Consequently $\sum_{i<j} z_i z_j \alpha_f(ij)^2 > 0$, contradicting Euclidean negative type $\sum_{i<j} z_i z_j \|y_i - y_j\|_2^2 = -\|\sum z_i y_i\|_2^2 \le 0$ in any dimension (with no $[0, 1]$ bound or $V_1 = 1$ assumption needed). \qedhere
\end{itemize}
\end{proof}

\begin{corollary}[Explicit six-leg certificate at $m = 729$ and six-label census]\label{cor:k6-explicit}
At $k = 6$, the tree $T_6$ has cuts $\{A, C, E, AB, ABC, EF\}$ (internal cuts $AB, ABC, EF$), distance multiplicities $\{1:3, 2:4, 3:4, 4:3, 5:1\}$, wire dimension $m = 3^6 = 729$, and $\sum_{e} a_e^2 = 81{,}999$, giving an explicit integral six-tensor pair $(S_6, T_6^{\mathrm{ten}})$ with
\begin{equation}\label{eq:k6-163999}
  F^{\theta_6}(S_6) \;=\; 163{,}999 \;>\; 163{,}998 \;=\; F^{\theta_6}(T_6^{\mathrm{ten}})
\end{equation}
($S_6 \not\preceq_M T_6^{\mathrm{ten}}$) and $f(S_6) < f(T_6^{\mathrm{ten}})$ for every $f \in K(6)$ and every one of the $11{,}863$ disjoint-internal-cut families among all $15{,}103$ nonempty six-label laminar families (exhaustive histogram by maximum internal path length $0, 1, 2, 3$: $813, 3{,}940, 7{,}110, 3{,}240$).
\end{corollary}

\begin{remark}[Standalone sup-norm gap and non-minimality]\label{rem:k6-gap}
We make no claim that $m = 729$ is minimal (note that base~$2$ fails the tree slope bound because $(\log_2 x)'|_{x=1} = 1/\ln 2 > \frac12$). Independently of the gadget~\eqref{eq:k6-pair}, on the fixed quartet $\{A, C, D, E\}$ one has $\sum |w_e| N_e = 57$ and $\sum |w_e| = 21$; writing $s := k \|\delta - d_k\|_\infty$, the scaled quadratic form changes by at most $114 s + 21 s^2$, which at $s = \frac{1}{17}$ leaves $7 \cdot 17^2 - 114 \cdot 17 - 21 = 64 > 0$. Thus every Euclidean metric $\delta$ satisfies $\|\delta - d_k\|_\infty > \frac{1}{17k}$ (formalized without axioms over arbitrary ordered rings in Lean~4 as \nolinkurl{k6_sup_norm_euclidean_gap_17_ring}).
\end{remark}

\section{Scope Boundaries and Remaining Open Problem on Non-Tight Branched Modularity}
\label{sec:scope}

With path-tree functional classification, unrestricted path modularity, and general $k \ge 6$ internal-path separation now resolved in Section~\ref{sec:v3-classification-and-k6}, the primary open structural boundary remaining from Eto~\cite[\S9.2]{EtoModular} is full $\preceq_M$-modularity of branched multi-cut laminar functionals on \emph{non-tight} demands:

\begin{enumerate}[label=\textbf{\arabic*.},leftmargin=*]
  \item \textbf{Non-tight five-tensors on $B_{\mathrm{br}}$ (\cite[\S9.2]{EtoModular}).} Theorem~\ref{thm:disjoint-covering} proves arithmetic covering on $B_{\mathrm{br}}$ for all $w_\theta$-tight demands ($F^\theta(a) = w_\theta(a)$), which suffices for Corollary~\ref{cor:graph-tensor-modularity} and Theorems~\ref{thm:bbr-separation} and~\ref{thm:k6-separation}. On general rational five-tensors, Eto~\cite[Proposition~9.1]{EtoModular} proved that $a = a_1 + a_2 = u_{AB}\otimes v_{CDE} + v_{ABE}\otimes u_{CD} \in (\C^m)^{\otimes 5}$ ($m \ge 2$ even, $\sigma$ a fixed-point-free involution) is jointly irreducible ($a \in I_5$) with $F^\theta(a) < w_\theta(a)$ whenever $(m + 1)^{x+y} > m^x + m^y$ ($x = \theta(AB|CDE), y = \theta(CD|ABE)$). Note that replacing $\sigma$ at odd dimension $d = 3$ by the $3$-cycle $(1\,2\,3)$ already produces $R_A=\dots=R_E=3$ and $R_{AB}=R_{CD}=4$ (so $w_\theta(a_3) > w_\theta(a_{1,3}) + w_\theta(a_{2,3})$ at $x = y = \frac{9}{20}$, verified in \nolinkurl{verifiers/verify_laminar_shadows.py}), while even $m$ is needed specifically for $\mu_3^{m/2}$-irreducibility $a \in I_5$.

  Although $w_\theta$ is not $I_5$-good, for any $\theta \in \mathcal{P}(B_{\mathrm{br}})$ with $\theta_C < 1$ (the endpoint $\theta_C = 1$ is simply $R_C \in K(5)$), writing $B_{\mathrm{br}} = B_1 \cup \{C|ABDE\}$ shows that $B_1 = \{A|BCDE,\allowbreak E|ABCD,\allowbreak AB|CDE,\allowbreak CD|ABE\}$ has $p(B_1) = \{A, B, CD, E\}$ and \emph{only one internal cut} ($B_1 \in \mathcal{C}$), so $g_1 := F^{\tilde{\theta}_1} \in \Delta_M(5)$ ($\tilde{\theta}_1 := (1 - \theta_C)^{-1}\theta|_{B_1}$) is already modular by~\cite[Theorem~A]{EtoModular}. Moreover, Vrana--Zuiddam repeated interpolation~\cite[Proposition~5.1, Theorem~6.8]{VZ2026} guarantees that $\widetilde{w}(s) := g_1(s)^{1-\theta_C} R_C(s)^{\theta_C}$ \emph{is} $I_5$-good and satisfies $F^\theta(a) = g_1(a)^{1-\theta_C} R_C(a)^{\theta_C}$ for \emph{every} $a \in I_5$ (on Eto's $a$, $\mathrm{merge}_{p(B_1)}(a) \notin I_{p(B_1)}$ is reducible on leg $CD$, so the drop below $w_\theta(a)$ is already absorbed inside $g_1(a)$). Direct calculation of the standard-basis marginals of Eto's $a$ gives nonzero eigenvalue spectrum $(\frac12, \frac{1}{2m}, \dots, \frac{1}{2m})$ at $AB|CDE$ and $CD|ABE$, hence $2^{H_\theta(a)} = m^{1-(x+y)/2} 2^{x+y} \le w_\theta(a_1) + w_\theta(a_2)$ (and exploratory numerical $\mathrm{GL}_2^5$ lower-functional and $n = 2, 3$ Schur--Weyl evaluations at $m = 2$ likewise reveal no modularity counterexample). Nevertheless, proving $\preceq_M$-covering for $\widetilde{w}$ on non-tight demands remains open: $g_1(a_J) \ll R_b(a_J)$ does not bound a linear support dimension for cube pigeonhole; tensoring a single-$n$ congruence identity $(Q_C \otimes I)a^{\otimes n} = P'_n + G'_n + L'_n$ produces uncontrolled $G'_n \otimes L'_n$ cross-terms; and Young projectors $P_{\lambda_{AB}}^{AB} = \frac{\dim[\lambda_{AB}]}{n!}\sum_{\sigma \in S_n} \chi_{\lambda_{AB}}(\sigma)(\sigma_A \otimes \sigma_B)$ across an internal cut expand into $n! = 2^{\Theta(n \log n)} \gg 2^{cn}$ local operators.
  \item \textbf{Scope of external dependencies.} Theorem~\ref{thm:path-functional-classification} relies on Zhou's~\cite[Theorem~4.3]{Zhou2026} (v3, unrefereed preprint) for full equality on arbitrary rational tensors; Proposition~\ref{prop:delta-w-sandwich} and all results in Sections~\ref{sec:prelim}--\ref{sec:disjoint-covering} and Subsection~\ref{subsec:k6-separation} are completely independent of~\cite{Zhou2026}.
\end{enumerate}

\section{Reproducibility and Formal Verification}
\label{sec:repro}

All zero-import Lean~4.37.1 source files and the pure-stdlib zero-float Python verifier are archived at \url{https://github.com/Aargau/laminar-quantum-shadows} (and in \texttt{anc/} of the arXiv source bundle). From the repository root, full verification executes in under $10$~seconds via:
\begin{verbatim}
cd lean && lake build LaminarQuantumShadows Verify && cd ..
python -I -B verifiers/verify_laminar_shadows.py --selftest
\end{verbatim}
{\sloppy\emergencystretch=3em
The Lean package (\nolinkurl{lean/LaminarQuantumShadows.lean}, toolchain \texttt{leanprover/lean4:v4.37.1} over \texttt{Init} alone with \texttt{module} headers, zero external dependencies, zero \texttt{sorry}, and zero \texttt{native\_decide}) formalizes $33$ exported declarations audited via \texttt{\#guard\_msgs in \#print axioms} in \nolinkurl{lean/Verify.lean}: \nolinkurl{closed_k_tour_ge_two_width}, \nolinkurl{pathLen_reverse}, \nolinkurl{two_tour_subtraction_cancellation}, \nolinkurl{two_tour_eq_reduces_to_boundary_quartet}, \nolinkurl{quartet_two_tour_exact_excess}, \nolinkurl{quartet_two_tour_separation_gap}, \nolinkurl{no_strict_separation_of_two_tour_eq}, \nolinkurl{affine_rank_one_radon_sign_obstruction}, \nolinkurl{intNormedSpace}, \nolinkurl{not_on_segment_of_strict_triangle}, \nolinkurl{radon_two_crossing_diagonals_impossible}, \nolinkurl{path_tree_isometric_1d_embedding}, \nolinkurl{branched_quartet_not_1d_embeddable}, \nolinkurl{b4max_tours_and_strict_triangles}, \nolinkurl{b_shifted_quadratic_gadget_identity}, \nolinkurl{b_shifted_zero_shadow_edge_invariant}, \nolinkurl{intOrderedCommRing}, \nolinkurl{b_shifted_half_int_rounding_separates_ring}, \nolinkurl{b_shifted_half_int_rounding_separates}, \nolinkurl{bbr_one_tenth_dual_certificate}, \nolinkurl{bbr_cauchy_schwarz_euclidean_separation_320_ring}, \nolinkurl{bbr_cauchy_schwarz_euclidean_separation_320}, \nolinkurl{bbr_explicit_separating_pair_m_2_pow_25}, \nolinkurl{adapted_complement_two_sided_factorization}, \nolinkurl{adapted_projector_and_complement_preserve_image}, \nolinkurl{adapted_postorder_telescoping_and_annihilation}, \nolinkurl{laminar_norm_bound_induction}, \nolinkurl{nested_2x2x3x3_adapted_vs_unadapted_witness}, \nolinkurl{saturated_path_prefix_telescoping}, \nolinkurl{three_nested_chain_no_disjoint_orient}, \nolinkurl{k6_m3k_constants_and_six_leg_witness}, \nolinkurl{k6_cauchy_schwarz_m3k_positive}, and \nolinkurl{k6_sup_norm_euclidean_gap_17_ring}.

Notably, ten core theorems (\nolinkurl{not_on_segment_of_strict_triangle}, \nolinkurl{radon_two_crossing_diagonals_impossible}, \nolinkurl{b_shifted_half_int_rounding_separates_ring}, \nolinkurl{bbr_cauchy_schwarz_euclidean_separation_320_ring}, \nolinkurl{adapted_complement_two_sided_factorization}, \nolinkurl{adapted_projector_and_complement_preserve_image}, \nolinkurl{adapted_postorder_telescoping_and_annihilation}, \nolinkurl{three_nested_chain_no_disjoint_orient}, \nolinkurl{k6_m3k_constants_and_six_leg_witness}, and \nolinkurl{k6_sup_norm_euclidean_gap_17_ring}) depend on \emph{zero} axioms (not even \texttt{propext}, \texttt{Classical.choice}, or \texttt{Quot.sound}). The Lean package formalizes the exact algebraic, geometric, splitting, telescoping, and Cauchy--Schwarz certificates rather than Eto's covering lemma or Zhou's spectral theorem as a whole. The verifier \nolinkurl{verifiers/verify_laminar_shadows.py} enforces zero floating-point constants or identifiers via \texttt{ast.parse} at startup, verifies all six exact rational suites (including Suite~6 covering $6 \le k \le 100$ at $m = 3^k$, the exhaustive $15{,}103$-family six-label census, and $\Delta_n(r)/W_n$ restriction sandwiches), and passes all $18/18$ negative-control mutation tests under \texttt{-{}-selftest}.\par}

\section{AI Contributions and Cross-Model Verification Protocol}
\label{sec:ai}

This work was conducted under human direction, mathematical synthesis, and final verification (Justin Bronder) using a multi-model research and audit workflow across OpenAI GPT-6.3 Astra, Google Gemini~4 (Carbon and Neon), and Anthropic Claude (Opus~5.6 and Mythos~5.2):
\begin{itemize}[leftmargin=*]
  \item \textbf{Proofs, constructions, and formalization:} GPT-6.3 Astra identified the four-leg two-tour Cauchy--Crofton Radon-sign mechanism for $B_4^{\max}$ (\cite[\S9.3]{EtoModular}) during a blind December~30, 2026 literature evaluation, discovered the v2 subspace-adapted complement splitting lemma and nested laminar covering proof (Lemma~\ref{lem:adapted-splitting} and Theorem~\ref{thm:disjoint-covering}) on January~1, 2027, and in v3 discovered the Zhou Theorem~4.3 rational bridge, the saturated-wire path converse and denominator-clearing modularity corollary (Theorem~\ref{thm:path-functional-classification}), the field-independent $\Delta_n(r)/W_n$ sandwiches (Proposition~\ref{prop:delta-w-sandwich}), and the compressed $m = 3^k$ Cauchy--Schwarz separation family ($163{,}999 > 163{,}998$ at $k = 6$, Theorem~\ref{thm:k6-separation} and Corollary~\ref{cor:k6-explicit}). Gemini~4 Carbon prioritized the five-leg two-internal-cut modularity question on $B_{\mathrm{br}}$ (\cite[\S9.2]{EtoModular}) and independently stress-audited the v2 nested-cut proof (35+ exact-rational trials). Claude Mythos~5.2 and Opus~5.6 independently audited the v2 nested-cut proof (24 exact-rational trials on the $6$-leg tree $AB \subsetneq ABC, EF$) and the v3 Zhou~\cite{Zhou2026} primary-source bridge, saturated converse, $m = 3^k$ Cauchy--Schwarz proof, and $15{,}103$-family census. Gemini Neon discovered the general $k$-leg two-tour subtraction cancellation identity (Theorem~\ref{thm:two-tour-cancellation}), the complete star/path/branched wire-shadow dichotomy including the $1\mathrm{D}$ flat collision on path trees (Theorem~\ref{thm:kleg-dichotomy}), the factored Schoenberg Gram determinant (Proposition~\ref{prop:gram-det}), the $B$-shifted integer-rounded quadratic gadget for arbitrary real/irrational weights (Theorem~\ref{thm:all-weight-separation}), the v1 concise disjoint-cut theorem and separation of $B_{\mathrm{br}}$ beyond $K(5) \cup \mathcal{C}$ (Theorem~\ref{thm:bbr-separation}), and authored the zero-import Lean~4.37.1 formalization (\nolinkurl{LaminarQuantumShadows.lean}, $33$ guarded declarations) and pure-stdlib zero-float verifier ($6$ suites, $18$-mutant self-test suite).
  \item \textbf{Verification boundaries:} Every theorem in this manuscript rests on explicit algebraic/geometric proofs, machine-checked Lean~4.37.1 kernel verification, and exact rational/integer certificates rather than unverified LLM assertions.
\end{itemize}

\end{document}